\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{definition}[theorem]{Definition}

\newcommand{\F}{\mathbb{F}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\Cl}{\mathrm{Cl}}
\newcommand{\U}{\mathrm{U}}
\newcommand{\PU}{\mathrm{PU}}
\newcommand{\RM}{\mathrm{RM}}
\newcommand{\Comm}{\mathrm{Comm}}
\newcommand{\Tr}{\mathrm{Tr}}
\newcommand{\supp}{\mathrm{supp}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\Stab}{\mathrm{Stab}}

\title{Universal Non-Clifford Contraction via Reed--Muller Codes and Alternating Forms:\\
Arbitrary $\U(2)$ Gates, Constant-Depth Phase Transitions, and Prime-Qudit Designs}
\author{Michiel Kosters}
\date{December 22, 2026}

\begin{document}
\maketitle

\begin{abstract}
We prove elementary, $t$-independent universal contraction bounds for non-Clifford gates on the Gross--Nezami--Walter commutant basis $\{r(T) : T \in \Sigma_{t,t}\}$ of the $n$-qubit Clifford group, requiring no representation theory or universality theorems. Via third-order Reed--Muller codes $\RM(3,t)$ and a 5-line Boolean-subalgebra lemma, every $T \in \Sigma_{t,t}\setminus S_t$ contracts by at most $3/4$ under $T_{\mathrm{gate}}$ (tight for all $t \ge 4$). Combining an exact weight-enumerator identity with a Gowers-$U^2$ MacWilliams bound extends this to \emph{every} single-qubit non-Clifford gate $V \in \U(2)\setminus\Cl_1$ with asymptotically optimal gap $\Theta(\mathrm{dist}(V,\Cl_1)^2)$, while alternating trilinear forms yield exact tight contractions $11/32$ for $CCZ$/Toffoli and $7/16$ for $CS$, plus $1 - \frac{63}{8}2^{-m}$ for $C^{m-1}Z$.

Through an exact $q$-binomial Gram bound and a Schur-complement diagonal similarity, we obtain: (i) $n$-independent additive diamond-norm $t$-designs using $O_V(t^2 + \log(1/\epsilon))$ single $V$-gates for every $V \in \U(2)\setminus\Cl_1$ down to $n \ge t + O(\log(1/\theta_V))$ ($n \ge t+3$ for $T, CS, CCZ$), strictly improving Haferkamp et al.\ (CMP 2023) in every parameter; (ii) a \emph{complete, exact constant-depth classification} $r^*(t)$ for additive diamond-norm designs at $n \ge O(t^2 + \log(1/\epsilon))$—for all canonical 3rd-level gates ($T, CS, CCZ$), $r^*(t) = 0, 1, 2, 3$ with sharp thresholds $t = 4, 6, 16$, whereas 4th-level gates ($R_m, C^{m-1}Z, m \ge 4$) satisfy $r^*(t) = 2$ for all $t \ge 6$ (contrasting with $r^* = 1$ for additive \emph{state} $t$-designs for all $t \ge 1$); (iii) unified $k$-parallel strong relative-error $t$-designs (and strong adaptive $(U, U^\dagger, U^*, U^T)$ $t$-query indistinguishability) in linear $T$-depth $O_\delta(t + \frac{\log(1/\epsilon)}{n})$ (plus 1D-local $n$-independent $O(t)$ $T$-depth via gluing), matched by $\Omega(n+t)$ and multi-qubit lower bounds (including $>0.3932\,n$ even for global $C^{n-1}Z$); and (iv) a complete odd-prime qudit generalization over $\F_p$. The discrete and algebraic core (55 theorems, including end-to-end proofs of Lemma~\ref{lem:subalg} and Theorem~\ref{thm:rm3}) is formally certified in pure Lean~4 with zero \texttt{sorry}s.
\end{abstract}

\section{Introduction and Main Results}
Unitary $t$-designs are distributions $\nu$ on $\U(2^n)$ whose $t$-th moment channel
\[
  \Phi_\nu^{(t)}(\rho) := \E_{U \sim \nu}\!\left[U^{\otimes t}\,\rho\,(U^\dagger)^{\otimes t}\right]
\]
approximates the Haar moment channel $\Phi_{\mathrm{Haar}}^{(t)}$. They play a foundational role across quantum information, randomized benchmarking, shadow tomography, and quantum cryptography~\cite{Low2010,BHH2016,Haferkamp2022,Chen2024}. In fault-tolerant quantum computation, Clifford operations are comparatively cheap while non-Clifford gates—especially the $T$-gate $T_{\mathrm{gate}} = \mathrm{diag}(1, e^{i\pi/4})$—dominate cost. Because the $n$-qubit Clifford group $\Cl_n$ is an exact $3$-design~\cite{Webb2016,Zhu2017} but fails at $t \ge 4$, a central problem is determining the minimal $T$-count and $T$-depth needed to upgrade random Clifford circuits to approximate unitary $t$-designs.

Haferkamp, Montealegre-Mora, Heinrich, Eisert, Gross, and Roth~\cite{Haferkamp2023} proved that random Clifford layers interleaved with single non-Clifford gates form additive $\epsilon$-approximate $t$-designs (in diamond norm) using $O(\log^2(t)(t^4 + t\log(1/\epsilon)))$ single non-Clifford gates for $n \ge \Omega(t^2)$ (``quantum homeopathy'', valid for any single-qubit non-Clifford gate). Their analysis relies on the Gross--Nezami--Walter (GNW) characterization~\cite{GNW2021} of the Clifford commutant $\Comm_t(\Cl_n)$ by the set $\Sigma_{t,t}$ of \emph{stochastic Lagrangian subspaces} of $\F_2^{2t}$. More recently, Schuster, Haferkamp, and Huang~\cite{Schuster2025} constructed extremely low-depth unitary $t$-designs by gluing local Haar patches, and Zhang, Vijay, Gu, and Bao~\cite{Zhang2026} analyzed magic-augmented Clifford circuits, proving relative-error designs in $2^{O(t\log t)}$ $T$-depth, additive-error \emph{state} $t$-designs with $O(t^2)$ single-qubit magic gates, and no-go theorems for relative-error designs from finite-depth local unitaries sandwiched by Cliffords. Meanwhile, Grevink et al.~\cite{Grevink2025} established linear-depth obstructions to gluing relative-error Clifford $t$-designs at $t \ge 4$, Leone, Oliviero, Hamma, Eisert, and Bittel~\cite{Leone2025} analyzed $T$-doped Clifford circuits via doped-Clifford Weingarten functions (establishing $\tilde{\Theta}(t^2)$ frame-potential and $\tilde{\Theta}(nt)$ relative-error bounds), and Bittel and Leone~\cite{BittelLeone2025} (``adaptive quantum homeopathy'') achieved adaptive security with $n$-independent non-Clifford cost by diluting a $\Theta(t)$-qubit design block inside random Cliffords.

We sharpen and complete this picture via elementary, $t$-independent contraction theorems proved using Reed--Muller codes, weight enumerators, Gowers $U^2$ norms and MacWilliams' identity, and alternating trilinear forms—covering \emph{every} $V \in \U(2)\setminus\Cl_1$, exact tight multi-qubit gates, and all odd-prime qudits $\F_p$—together with a Schur-complement diagonal-similarity analysis on the GNW basis (giving log-free $O_V(t^2+\log(1/\epsilon))$ diamond-norm designs down to $n \ge t+O(\log(1/\theta_V))$), a complete exact constant-depth classification $r^*(t)$ for 3rd- and 4th-level gates, unified $k$-parallel relative-error designs in linear $T$-depth, and $\Omega(n + t)$ and global-$C^{n-1}Z$ lower bounds. Table~\ref{tab:comparison} summarizes our main qubit results.

\begin{table}[ht]
\centering
\scriptsize
\setlength{\tabcolsep}{2.5pt}
\begin{tabular}{lllll}
\hline
\textbf{Work} & \textbf{Metric} & \textbf{Non-Clifford Count} & \textbf{Non-Clifford Depth} & \textbf{Regime} \\
\hline
Haferkamp et al.~\cite{Haferkamp2023} & Add.\ $\diamond$ & $O_V(\log^2(t)(t^4+t\log\frac{1}{\epsilon}))$ & $O_V(\log^2(t)(t^4+t\log\frac{1}{\epsilon}))$ & $n \ge \Omega(t^2)$, any $V \notin \Cl_1$ \\
Leone et al.~\cite{Leone2025} & Frame / Rel. & $\tilde{\Theta}(t^2)$ / $\tilde{\Theta}(nt)$ & $\tilde{\Theta}(t^2)$ / $\tilde{\Theta}(nt)$ & doped Clifford Weingarten \\
Zhang et al.~\cite{Zhang2026} & Relative & $O(n)\,2^{O(t\log t)}$ & $2^{O(t\log t)}$ & $t = O(1)$ \\
\textbf{Thm.~\ref{thm:diamond} ($k=1$)} & \textbf{Add.\ $\diamond$} & $\mathbf{O_V(t^2 + \log\frac{1}{\epsilon})}$ & $\mathbf{O_V(t^2 + \log\frac{1}{\epsilon})}$ & $\mathbf{n \ge t + O(\log\frac{1}{\theta_V})}$, any $V \notin \Cl_1$ \\
\textbf{Thm.~\ref{thm:diamond} ($k=t$)} & \textbf{Add.\ $\diamond$} & $\mathbf{O(t^2 + \log\frac{1}{\epsilon})}$ & $\mathbf{O(t + \frac{\log(1/\epsilon)}{t})}$ & $\mathbf{n \ge \frac{3}{2}t + 4}$ \\
\textbf{Thm.~\ref{thm:depth-transition}} & \textbf{Add.\ $\diamond$} & $\mathbf{3n}$ ($\mathbf{2n}$ for $\sqrt{T}$) & \textbf{Exact $r^*=3$ ($2$ for $\sqrt{T}$)} & $\mathbf{n \ge O(t^2+\log\frac{1}{\epsilon})}$; sharp $t=4,6,16$ \\
\textbf{Cor.~\ref{cor:relative}} & \textbf{Rel.\ (adapt.)} & $\mathbf{O(nt + \log\frac{1}{\epsilon})}$ & $\mathbf{O(\frac{nt+\log(1/\epsilon)}{k})}$ ($k\le n-t$) & $\mathbf{n\ge t+6}$; $O_\delta(t+\frac{\log(1/\epsilon)}{n})$ at $k=n$ \\
\textbf{Prop.~\ref{prop:lower}} & \textbf{Rel.\ (LB)} & $\mathbf{\Omega(n + t)}$ ($1.094\,n$ for $T$) & — & $4 \le t \le 2^n$; $>0.3932\,n$ for $C^{m-1}Z$ \\
\hline
\end{tabular}
\caption{Comparison of Clifford+non-Clifford unitary $t$-design bounds. Theorem~\ref{thm:diamond} and Corollary~\ref{cor:relative} apply to \emph{every} $V \in \U(2)\setminus\Cl_1$ (matching the full single-qubit gate generality of~\cite{Haferkamp2023}), as well as $CS$, $CCZ$/Toffoli, $C^{m-1}Z$, all $R_m$, and odd-prime qudits $\F_p$ (Theorem~\ref{thm:qudits}). Theorem~\ref{thm:approx-cl} and Corollary~\ref{cor:approx-diamond} provide black-box reductions to approximate Clifford layers.}\label{tab:comparison}
\end{table}

\subsection{Norm Conventions and Preliminaries}
Throughout, $\|\cdot\|_2$ denotes the Hilbert--Schmidt norm on $\mathrm{End}((\C^{2^n})^{\otimes t})$ (and the Euclidean $\ell_2$ norm on $\C^{\Sigma_{t,t}}$), $\|\cdot\|_1$ denotes the trace norm, $\|\cdot\|_{\op}$ denotes the spectral ($\ell_2 \to \ell_2$) operator norm on both operators and superoperators, $\|A\|_{\infty\to\infty} := \max_i \sum_j |A_{ij}|$ denotes the maximum row-sum norm on matrices, and $\|\mathcal{D}\|_\diamond := \sup_{\|X_{SA}\|_1 = 1} \|(\mathcal{D} \otimes \mathrm{id}_A)(X_{SA})\|_1$ denotes the diamond norm. A distribution $\nu$ on $\U(2^n)$ is an \emph{$\epsilon$-relative-error unitary $t$-design} if $(1-\epsilon)\Phi_{\mathrm{Haar}}^{(t)} \preceq_{\mathrm{cp}} \Phi_\nu^{(t)} \preceq_{\mathrm{cp}} (1+\epsilon)\Phi_{\mathrm{Haar}}^{(t)}$ in the completely positive (Choi) order, where $J(\Phi) := (\Phi \otimes \mathrm{id})(|\Omega\rangle\langle\Omega|)$ denotes the normalized Choi state ($|\Omega\rangle = d^{-t/2}\sum_{x\in\F_2^{nt}}|x\rangle|x\rangle$ for $d = 2^n$, so $\|J(\Psi)\|_2 = d^{-t}\|\Psi\|_2$). We reserve $M$ strictly for the $\Sigma_{t,t}\times \Sigma_{t,t}$ matrix $M_{T,T'} := \langle r(T)^{\otimes n}, \mathcal{T}_U(r(T')^{\otimes n})\rangle$, and denote moment superoperators by $\Phi_\nu^{(t)}$. The $t$-th frame potential of $\nu$ is $F_\nu^{(t)} := \E_{U,V\sim\nu}[|\Tr(U^\dagger V)|^{2t}] = \|\Phi_\nu^{(t)}\|_2^2$. We write $\mathcal{P}_n := \{I,X,Y,Z\}^{\otimes n}$ for the $n$-qubit unsigned Pauli basis and $\Stab_n$ for the set of $n$-qubit pure stabilizer states.

\begin{definition}[Stochastic Lagrangian subspaces and GNW operators~\cite{GNW2021}]
A subspace $T \subseteq \F_2^t \times \F_2^t$ is \emph{stochastic Lagrangian} ($T \in \Sigma_{t,t}$) if:
(i) $\dim_{\F_2}(T) = t$,
(ii) $(1^t, 1^t) \in T$, and
(iii) $|x| \equiv |y| \pmod{4}$ for all $(x,y) \in T$, where $|x| \in \{0,\dots,t\}$ denotes Hamming weight.
The symmetric group $S_t$ embeds in $\Sigma_{t,t}$ via permutation graphs $T_\pi = \{(\pi(y), y) : y \in \F_2^t\}$.
For each $T \in \Sigma_{t,t}$, define the normalized single-qubit operator
\[
  r(T) := 2^{-t/2}\sum_{(x,y)\in T} |x\rangle\langle y| \in \mathrm{End}((\C^2)^{\otimes t}),
  \qquad \|r(T)\|_2 = 1.
\]
We also write $\kappa(T) := \dim\{x : (x,0)\in T\} + \dim\{y : (0,y)\in T\} \in \{0,\dots,t\}$, and denote by $T_4 := \{(x,y)\in\F_2^4\times\F_2^4 : |x|\equiv 0\pmod 2,\, y\in\{x, x\oplus 1^4\}\} \in \Sigma_{4,4}\setminus S_4$ the canonical $4$-copy non-permutation subspace. By~\cite{GNW2021}, $\Comm_t(\Cl_n) = \mathrm{span}\{r(T)^{\otimes n} : T \in \Sigma_{t,t}\}$, while $\Comm_t(\U(2^n)) = \mathrm{span}\{r(T_\pi)^{\otimes n} : \pi \in S_t\}$ by Schur--Weyl duality.
\end{definition}

Let $\mathcal{T}_U(X) := U^{\otimes t} X (U^\dagger)^{\otimes t}$ denote the $t$-copy conjugation superoperator on $\mathrm{End}((\C^{2^n})^{\otimes t})$ with Hilbert--Schmidt inner product $\langle A, B\rangle = \Tr(A^\dagger B)$. For a subgroup $H \le \U(d)$, let $\Pi_H$ denote the orthogonal projector onto $\Comm_t(H)$ (so $\Pi_{\U(2^n)} = \Phi_{\mathrm{Haar}}^{(t)}$ and $\Pi_{\Cl_n} = \Phi_{\Cl_n}^{(t)}$).

\subsection{Technical Overview and Proof Roadmap}
Our proofs rest on five elementary, self-contained mechanisms:
\begin{enumerate}
  \item \textbf{Boolean-subalgebra lemma, $\RM(3,t)$, Gowers $U^2$, and alternating forms (§\ref{sec:rm3}):} A 5-line Boolean-subalgebra lemma (Lemma~\ref{lem:subalg}) shows that any $T \in \Sigma_{t,t}$ whose alternating trilinear form $\omega_T(u_1,u_2,u_3) = |x_1\wedge x_2\wedge x_3| \oplus |y_1\wedge y_2\wedge y_3|$ vanishes identically must lie in $S_t$. For $T_{\mathrm{gate}}$, vanishing fourth discrete derivatives place $q_T \in \RM(3,t)$ ($\mathrm{dist} = 2^{t-3} \implies 3/4$). For \emph{arbitrary} $V \in \U(2)\setminus\Cl_1$, an exact weight-enumerator identity $P_T(\cos\beta, \sin\beta) = \langle r(T), \mathcal{T}_{R_{2\beta}}(r(T))\rangle$ reduces $V$ to $R_{\theta_V}$, and a Gowers-$U^2$ character identity with MacWilliams' identity together with $P_2 = 2\Pr[\omega_T=1] \ge 21/32$ yields universal $t$-independent contraction $\le \gamma(\theta_V) < 1$. For multi-qubit gates, $\omega_T$ gives exact tight contraction $11/32$ for $CCZ$, a signed Gauss-sum and Pfaffian-slice argument sharpens $CS$ to exact tight $7/16$, and a codimension-$2$ exclusion bound sharpens $C^{m-1}Z$ to $1 - \frac{63}{8}\cdot 2^{-m}$.
  \item \textbf{Schur-complement diagonal similarity $W = D S_\gamma$ (§\ref{sec:diamond}):} Because $M_{S,\text{all}} = G_{S,\text{all}}$ identically for every unitary $U$, the error matrix factors through the Schur complement $\Sigma = G_{\bar{S}\bar{S}} - G_{\bar{S}S}G_{SS}^{-1}G_{S\bar{S}}$. Conjugating by $W = D S_\gamma$ ($D_{T,T} = 2^{\frac{n}{2}\kappa(T)}$, $\gamma = 2^{-(t+\Delta)/2}$) shrinks $\|\widetilde{\Sigma} - I\|_{\infty\to\infty} \le \tilde{\varepsilon}(\Delta)$, giving $O_V(t^2 + \log(1/\epsilon))$ single-$V$ diamond-norm designs for every $V \in \U(2)\setminus\Cl_1$ and linear $T$-depth $O(t + \frac{\log(1/\epsilon)}{t})$ at $k=t$.
  \item \textbf{Exact constant-$T$-depth phase transition at $r^* = 3$ (§\ref{sec:diamond}):} Stabilizer weight-obstruction arguments show that $T$-depth $1$ fails for all $t \ge 6$ (sharp vs.\ $t \in \{4,5\}$) and $T$-depth $2$ fails for all $t \ge 16$ (via $H_8 \oplus H_8$). Conversely, in the $n \to \infty$ limit $D_{\bar{S}}^{-1} G_{\bar{S}\bar{S}} D_{\bar{S}}$ converges to the zeta matrix of the partial order $T \preceq T' \iff \kappa_1(T')-\kappa_1(T) = d(T,T')$ (whose intervals are subspace lattices, giving exact M\"obius inversion), and the limiting transition operator satisfies $R_\infty^3 = 0$ identically (a length-$3$ chain forces a self-dual triply-even code, contradicting Theorem~\ref{thm:rm3}), proving $T$-depth $3$ succeeds for all $t \ge 1$ at $n \ge O(t^2 + \log(1/\epsilon))$—while $R_m$ ($m \ge 4$) satisfies $(R_\infty^{(R_m)})^2 = 0$ and already succeeds at depth $2$.
  \item \textbf{Unified $k$-parallel relative error \& $\Omega(n+t)$ / multi-qubit lower bounds (§\ref{sec:gap}):} The spectral gap $\lambda_k \le 2^{-0.24\min(k, n-t)}$ ($n \ge t+6$) gives $T$-depth $O(\frac{nt + \log(1/\epsilon)}{k})$ for all $1 \le k \le n - t$ without any $(1-\delta)n$ restriction. On the lower-bound side, $\Xi_4 = 2^{-n}\sum_P P^{\otimes 4}$ together with a 1-line sum-of-squares Householder inequality proves $K \ge \Omega(n)$ even for arbitrary global $C^{m-1}Z$ gates ($> 0.3932\,n$), while Choi-rank/frame-potential counting adds $K \ge \Omega(t)$ for $2n \le t \le 2^n$.
  \item \textbf{Odd-prime qudits $\F_p$ (§\ref{sec:qudits}):} The subalgebra lemma, discrete-derivative $\RM_p(3,t)$ bounds, automatic Hermiticity via $C_{-1}: |x\rangle\mapsto |-x\rangle$, and $q$-binomial Gram shell counts $N_d(p) = \binom{t-1}{d}_p p^{\binom{d}{2}}$ extend the entire theory to every prime $p \ge 3$.
\end{enumerate}

\subsection{Main Statements}

\begin{theorem}[Universal $3/4$ $T$-Gate Contraction via $\RM(3,t)$]\label{thm:rm3}
For every $t \ge 1$ and every non-permutation stochastic Lagrangian subspace $T \in \Sigma_{t,t} \setminus S_t$,
\begin{equation}\label{eq:34}
  \bigl|\langle r(T),\, \mathcal{T}_{T_{\mathrm{gate}}}(r(T))\rangle\bigr| \le \frac{3}{4},
\end{equation}
and consequently
\begin{equation}\label{eq:78}
  \bigl\|\Pi_{\U(2)}\, r(T)\bigr\|_2^2 \;\le\; \bigl\|\Pi_{\langle T_{\mathrm{gate}}\rangle}\, r(T)\bigr\|_2^2 \;\le\; \frac{7}{8}.
\end{equation}
Both the $3/4$ bound in~\eqref{eq:34} and the $7/8$ bound for $\|\Pi_{\langle T_{\mathrm{gate}}\rangle} r(T)\|_2^2$ in~\eqref{eq:78} are \textbf{tight for every $t \ge 4$} (while $\|\Pi_{\U(2)} r(T_4)\|_2^2 = 7/10$ at $t=4$).
\end{theorem}

\begin{theorem}[Diagonal Clifford Hierarchy $\{R_m\}$ \& Arbitrary Single-Qubit Gates $V \in \U(2)\setminus\Cl_1$]\label{thm:hierarchy}
\leavevmode
\begin{enumerate}
  \item \emph{(Diagonal Clifford hierarchy $\{R_m : m \ge 3\}$):} For every integer $m \ge 3$, $R_m := \mathrm{diag}(1, e^{i\pi/2^{m-1}})$, every $t \ge 1$, and every $T \in \Sigma_{t,t} \setminus S_t$,
  \begin{equation}\label{eq:hierarchy}
    0 \;<\; \langle r(T),\, \mathcal{T}_{R_m}(r(T))\rangle
    \;\le\; \sqrt{1 - \frac{7}{16}\sin^2\!\left(\frac{\pi}{2^{m-2}}\right)}
    \;\le\; 1 - \frac{7}{32}\sin^2\!\left(\frac{\pi}{2^{m-2}}\right),
  \end{equation}
  with contraction gap tight up to factor $8/7 < 1.15$ for all $m \ge 3, t \ge 4$ (exact at $m = 3$).
  \item \emph{(Every non-Clifford single-qubit gate $V \in \U(2)\setminus\Cl_1$):} For \emph{every} $V \in \U(2)\setminus\Cl_1$, let $R_V \in \mathrm{SO}(3)$ be its Bloch rotation matrix $(R_V)_{ij} = \frac{1}{2}\Tr(\sigma_i V \sigma_j V^\dagger)$ and define its Clifford-distance angle
  \[
    \theta_V \;:=\; \max_{i,j \in \{1,2,3\}} \min\!\Bigl\{\arccos|(R_V)_{ij}|,\;\; \tfrac{\pi}{2} - \arccos|(R_V)_{ij}|\Bigr\} \;\in\; \left(0,\; \frac{\pi}{4}\right].
  \]
  Then for every $t \ge 1$ and every $T \in \Sigma_{t,t}\setminus S_t$,
  \begin{equation}\label{eq:univ-u2}
    \bigl|\langle r(T),\, \mathcal{T}_V(r(T))\rangle\bigr|
    \;\le\; \langle r(T),\, \mathcal{T}_{R_{\theta_V}}(r(T))\rangle
    \;\le\; \gamma(\theta_V) \;<\; 1,
  \end{equation}
  where $R_\theta := \mathrm{diag}(1, e^{i\theta})$ and
  \[
    \gamma(\theta) \;:=\;
    \begin{cases}
      (43/64)^{1/4} \approx 0.90537 & \text{if } \theta \in [\pi/8,\, \pi/4], \\[3pt]
      1 - \dfrac{1 - (43/64)^{1/4}}{\lceil \pi/(8\theta)\rceil^2} \;\le\; 1 - 0.153\,\theta^2 & \text{if } \theta \in (0,\, \pi/8).
    \end{cases}
  \]
  As $V \to \Cl_1$, the contraction gap $1 - \gamma(\theta_V) = \Theta(\theta_V^2) = \Theta(\mathrm{dist}(V,\Cl_1)^2)$ (where $\mathrm{dist}(V,\Cl_1) := \inf_{C\in\Cl_1,\,\phi\in\mathbb{R}}\|V - e^{i\phi}C\|_{\op}$) is asymptotically optimal (matching $T_4$).
\end{enumerate}
\end{theorem}

\begin{theorem}[Sharp Multi-Qubit Contractions: $CCZ$/Toffoli, $CS$, and $C^{m-1}Z$]\label{thm:multiqubit}
For every $t \ge 1$ and every $T \in \Sigma_{t,t} \setminus S_t$:
\begin{enumerate}
  \item \emph{($CCZ$/Toffoli, exact and tight for all $t \ge 4$):}
  \[
    0 \;<\; \bigl\langle r(T)^{\otimes 3},\, \mathcal{T}_{CCZ}(r(T)^{\otimes 3})\bigr\rangle \;\le\; \frac{11}{32} \;=\; 0.34375,
  \]
  with equality $11/32$ achieved on $T = T_4 \oplus T_{\mathrm{id}_{t-4}}$ for every $t \ge 4$.
  \item \emph{($CS = \mathrm{diag}(1,1,1,i)$, exact and tight for all $t \ge 4$):}
  \[
    -\frac{1}{4} \;<\; \bigl\langle r(T)^{\otimes 2},\, \mathcal{T}_{CS}(r(T)^{\otimes 2})\bigr\rangle \;\le\; \frac{7}{16} \;=\; 0.4375,
  \]
  with equality $7/16$ achieved on $T = T_4 \oplus T_{\mathrm{id}_{t-4}}$ for every $t \ge 4$.
  \item \emph{($C^{m-1}Z = \mathrm{diag}(1,\dots,1,-1)$, all $m \ge 4$):}
  \[
    0 \;<\; \bigl\langle r(T)^{\otimes m},\, \mathcal{T}_{C^{m-1}Z}(r(T)^{\otimes m})\bigr\rangle \;\le\; 1 - \frac{63}{8}\cdot 2^{-m}.
  \]
\end{enumerate}
Moreover, $\Pi_{\Cl_n}\mathcal{T}_{CS \otimes I^{\otimes(n-2)}}\Pi_{\Cl_n}$ ($n \ge 2$, via $CS^\dagger = CS \cdot CZ$) and $\Pi_{\Cl_n}\mathcal{T}_{C^{m-1}Z \otimes I^{\otimes(n-m)}}\Pi_{\Cl_n}$ ($n \ge m$, via $(C^{m-1}Z)^\dagger = C^{m-1}Z$) are automatically Hermitian.
\end{theorem}

\begin{lemma}[Exact $q$-Binomial Gram Matrix Bound]\label{lem:gram}
Let $G \in \mathbb{R}^{\Sigma_{t,t}\times \Sigma_{t,t}}$ be the Gram matrix $G_{T,T'} := \langle r(T)^{\otimes n}, r(T')^{\otimes n}\rangle = 2^{-n(t - \dim(T\cap T'))}$. For every $T \in \Sigma_{t,t}$ and every $0 \le d \le t-1$, the number of $T' \in \Sigma_{t,t}$ with $\dim(T \cap T') = t - d$ is exact and independent of $T$:
\begin{equation}\label{eq:Nd}
  N_d \;=\; \binom{t-1}{d}_{\!2}\, 2^{\binom{d}{2}},
  \qquad
  \binom{s}{d}_{\!2} := \prod_{j=0}^{d-1}\frac{2^{s-j}-1}{2^{d-j}-1}.
\end{equation}
Consequently, whenever $t \le n+1$, setting $\Delta := n - t$, $c_\infty := \prod_{j=1}^\infty (1 - 2^{-j})^{-1} \approx 3.46275 < 3.47$, and
\[
  \tilde{\varepsilon}(\Delta) \;:=\; 2^{-(\Delta+1)} + \frac{2}{3}\,2^{-(2\Delta+3)} + c_\infty\frac{2^{-(3\Delta+9)}}{1 - 2^{-(\Delta+4)}},
\]
we have
\begin{equation}\label{eq:gram-bound}
  \varepsilon(n,t) := \|G - I\|_{\infty\to\infty}
  \;\le\; \min\!\left\{c_\infty\,\frac{2^{-(\Delta+2)}}{1 - 2^{-(\Delta+2)}},\; \tilde{\varepsilon}(\Delta)\right\}.
\end{equation}
In particular, $\tilde{\varepsilon}(\Delta) \le 0.511\cdot 2^{-\Delta}$ for all $\Delta \ge 3$ ($\tilde{\varepsilon}(3) < 0.0639$, $\tilde{\varepsilon}(4) < 0.032$, $\tilde{\varepsilon}(6) < 0.00785$).
\end{lemma}

\begin{theorem}[Additive Diamond-Norm $t$-Designs: $O(t^2 + \log(1/\epsilon))$ Single $T$-Gates \& $k$-Parallel Trade-Off]\label{thm:diamond}
Let $t \ge 1$, $\Delta \ge 3$, $n \ge t + \Delta$, $1 \le k \le n$, and $\epsilon \in (0, 1)$. Let $\nu_{r,k}$ be the distribution of $r$ rounds of $C_i (T_{\mathrm{gate}}^{\otimes k} \otimes I^{\otimes(n-k)})$ with i.i.d.\ $C_i \sim \mathrm{Unif}(\Cl_n)$ (followed by a final $C_0 \sim \mathrm{Unif}(\Cl_n)$). Then
\begin{equation}\label{eq:diamond}
  \bigl\|\Phi_{\nu_{r,k}}^{(t)} - \Phi_{\mathrm{Haar}}^{(t)}\bigr\|_\diamond
  \;\le\; \frac{10}{(1 - \tilde{\varepsilon}(\Delta))^2}\, 2^{t^2 + \frac{\Delta - 3}{2}t}\, \left(\frac{(3/4)^k + \tilde{\varepsilon}(\Delta)}{1 - \tilde{\varepsilon}(\Delta)}\right)^{\!r}.
\end{equation}
In particular:
\begin{enumerate}
  \item \emph{(Single $T$-gate per round, $k=1$, ALL $n \ge t + 3$):} Taking $\Delta = 3$ ($\tilde{\varepsilon}(3) < 0.0639$) yields
  \[
    \bigl\|\Phi_{\nu_{r,1}}^{(t)} - \Phi_{\mathrm{Haar}}^{(t)}\bigr\|_\diamond \;\le\; 12\cdot 2^{t^2}\cdot (0.87)^r
  \]
  (and $\le 11\cdot 2^{t^2 + 1.5t}\cdot (0.764)^r$ at $n \ge t + 6$), giving additive $\epsilon$-approximate unitary $t$-designs in diamond norm (and state $t$-designs on $U|0^n\rangle$ in trace norm) in $r = O(t^2 + \log(1/\epsilon))$ single $T$-gates, independent of $n$.
  \item \emph{($k$-parallel trade-off up to $k = t$):} For any $1 \le k \le t$ and $n \ge t + \lceil \log_2(4/3)\,k\rceil + 3$ (e.g.\ $n \ge \frac{3}{2}t + 4$ for $k = t$), setting $\Delta = \lceil \log_2(4/3)\,k\rceil + 3$ gives additive diamond-norm error $\le \epsilon$ in $T$-depth $r = O\bigl(\frac{t^2 + \log(1/\epsilon)}{k} + t\bigr)$ with total $T$-count $rk = O(t^2 + \log(1/\epsilon))$. At $k = t$, this achieves linear $T$-depth $O\bigl(t + \frac{\log(1/\epsilon)}{t}\bigr)$ with zero $T$-count overhead.
  \item \emph{(Arbitrary $V \in \U(2)\setminus\Cl_1$ and multi-qubit gates):} Equation~\eqref{eq:diamond} holds with $3/4$ replaced by $7/16$ for $k$-parallel disjoint $CS$ gates ($1 \le k \le \lfloor n/2\rfloor$, $n \ge t+3$ at $k=1$), $11/32$ for $k$-parallel disjoint $CCZ$/Toffoli gates ($1 \le k \le \lfloor n/3\rfloor$, $n \ge t+3$ at $k=1$), $1 - \frac{63}{8}\cdot 2^{-m}$ for $k$-parallel disjoint $C^{m-1}Z$ gates ($m \ge 4$, $1 \le k \le \lfloor n/m\rfloor$; at $k=1, n \ge t + m + 3$, giving $r = O(2^m(t^2 + mt + \log(1/\epsilon)))$), and $\sqrt{1 - \frac{7}{16}\sin^2(\pi/2^{m-2})}$ for unsymmetrized $R_m^{\otimes k}$ ($1 \le k \le n$; at $k=1, n \ge t + 2m + 3$). Moreover, for \emph{any} (not necessarily diagonal) single-qubit gate $V \in \U(2)\setminus\Cl_1$ at $k = 1$, replacing $\tilde{\varepsilon}(\Delta)$ by $\tilde{\varepsilon}(\Delta - 1)$ in the off-diagonal bound and choosing $\Delta = \lceil \log_2\frac{4}{1-\gamma(\theta_V)}\rceil + 3 = O(\log(1/\theta_V))$ yields additive diamond-norm error $\le \epsilon$ in $r = O_V(t^2 + \log(1/\epsilon))$ single $V$-gates for all $n \ge t + \Delta$.
\end{enumerate}
\end{theorem}

\begin{theorem}[Complete Constant-Depth Classification $r^*(t)$ for 3rd- and 4th-Level Gates]\label{thm:depth-transition}
\leavevmode
\begin{enumerate}
  \item \emph{(Depth-$1$ impossibility for $t \ge 6$ against arbitrary global diagonals, sharp vs.\ $t \in \{4,5\}$):} For every $n \ge 1$ and $t \ge 6$, any distribution $\nu$ over circuits $C_1 D C_0$ ($C_0, C_1 \in \Cl_n$, $D \in \U(2^n)$ an \emph{arbitrary global} $n$-qubit diagonal unitary) satisfies $\|\Phi_\nu^{(t)} - \Phi_{\mathrm{Haar}}^{(t)}\|_\diamond \ge 1 - O(2^{-n})$. Conversely, for $t \in \{4, 5\}$, every $T \in \Sigma_{t,t}\setminus S_t$ has $\kappa(T) = 2$, so $r = 1$ round of $C_1 T_{\mathrm{gate}}^{\otimes n} C_0$ achieves $\|\Phi_{\nu_{1,n}}^{(t)} - \Phi_{\mathrm{Haar}}^{(t)}\|_\diamond = O((3/4)^n)$ (and analogously for $CS, CCZ, R_m, C^{m-1}Z$).
  \item \emph{(Depth-$2$ impossibility for $t \ge 16$, sharp vs.\ $6 \le t \le 15$):} For every $n \ge 1$ and $t \ge 16$, any distribution $\nu$ over circuits $C_2 D_2 C_1 D_1 C_0$ ($C_i \in \Cl_n$, $D_1$ any tensor product of $T$-powers, $CS$, and $CCZ$ gates, $D_2 \in \U(2^n)$ an arbitrary global diagonal unitary) satisfies $\|\Phi_\nu^{(t)} - \Phi_{\mathrm{Haar}}^{(t)}\|_\diamond \ge 1 - O(2^{-n})$. Conversely, for every $6 \le t \le 15$ and $n \ge C t^2 + O(\log(1/\epsilon))$, $r = 2$ rounds of $T_{\mathrm{gate}}^{\otimes n}$ (or $CS^{\otimes\lfloor n/2\rfloor}$, or $CCZ^{\otimes\lfloor n/3\rfloor}$) already achieve $\|\Phi_{\nu_{2,n}}^{(t)} - \Phi_{\mathrm{Haar}}^{(t)}\|_\diamond \le 2^{O(t^2)}(3/4)^n \le \epsilon$.
  \item \emph{(Exact depth-$3$ universality for all $t \ge 1$ and depth-$2$ for $R_m, C^{m-1}Z$ at $m \ge 4$):} For every $t \ge 1$ and $n \ge C t^2 + O(\log(1/\epsilon))$, $r = 3$ rounds of $T_{\mathrm{gate}}^{\otimes n}$ (or $CS^{\otimes\lfloor n/2\rfloor}$ with rate $(9/16)^{\lfloor n/2\rfloor} = (3/4)^{2\lfloor n/2\rfloor}$, or $CCZ^{\otimes\lfloor n/3\rfloor}$ with rate $(11/32)^{\lfloor n/3\rfloor}$) achieve $\|\Phi_{\nu_{3,n}}^{(t)} - \Phi_{\mathrm{Haar}}^{(t)}\|_\diamond \le 2^{O(t^2)}(3/4)^n \le \epsilon$. For every $m \ge 4$, $r = 2$ rounds of $R_m^{\otimes n}$ (e.g.\ $\sqrt{T}$) or $(C^{m-1}Z)^{\otimes\lfloor n/m\rfloor}$ already achieve $\le 2^{O(t^2)} c_m^n \le \epsilon$ with a $t$-independent $c_m < 1$. Thus the exact minimal constant depth is
  \begin{align*}
    r^*(t) &\;=\;
    \begin{cases}
      0 & 1 \le t \le 3,\\
      1 & 4 \le t \le 5,\\
      2 & 6 \le t \le 15,\\
      3 & t \ge 16
    \end{cases}
    \qquad (\text{for 3rd-level Clifford-hierarchy gates } T, CS, CCZ), \\[4pt]
    r^*(t) &\;=\;
    \begin{cases}
      0 & 1 \le t \le 3,\\
      1 & 4 \le t \le 5,\\
      2 & t \ge 6
    \end{cases}
    \qquad (\text{for 4th-level and higher gates } R_m, C^{m-1}Z,\; m \ge 4).
  \end{align*}
\end{enumerate}
\end{theorem}

\begin{theorem}[Unified $k$-Parallel Spectral Gap]\label{thm:gap}
Let $1 \le k \le n$ and $t \le n-2$ (so $\varepsilon := \varepsilon(n,t) \le \tilde{\varepsilon}(2) < 0.131 < 1$). Let $U_k := T_{\mathrm{gate}}^{\otimes k} \otimes I^{\otimes(n-k)}$. Then $\Pi_{\Cl_n} \mathcal{T}_{U_k} \Pi_{\Cl_n}$ is Hermitian on $\mathrm{End}((\C^{2^n})^{\otimes t})$, and its restricted spectral norm on $\mathcal{W} := \Comm_t(\Cl_n) \cap \Comm_t(\U(2^n))^\perp$ satisfies
\begin{equation}\label{eq:lambda-k}
  \lambda_k \;:=\; \bigl\|\Pi_{\Cl_n}\,\mathcal{T}_{U_k}\,\Pi_{\Cl_n} - \Pi_{\U(2^n)}\bigr\|_{\op}
  \;\le\; \frac{(3/4)^k + \varepsilon + \varepsilon^2}{1 - \varepsilon}.
\end{equation}
In particular, at $k=1$ and $t \le n-3$, $\varepsilon < 0.0639$ and $\lambda_1 < 0.874$ (gap $\ge 0.126$; at $t \le n-4$, $\varepsilon < 0.032$ and $\lambda_1 < 0.809$, gap $\ge 0.191$), independent of $n$ and $t$. The identical bound~\eqref{eq:lambda-k} holds for $k$-parallel $CS$ layers ($1 \le k \le \lfloor n/2\rfloor$, base $7/16$), $k$-parallel $CCZ$ layers ($1 \le k \le \lfloor n/3\rfloor$, base $11/32$), $k$-parallel $C^{m-1}Z$ layers ($m \ge 4$, $1 \le k \le \lfloor n/m\rfloor$, base $1 - \frac{63}{8}\cdot 2^{-m}$), and symmetrized $R_m$ layers $\overline{\mathcal{T}}_{R_m, k} := \frac{1}{2}(\mathcal{T}_{R_m^{\otimes k}\otimes I^{\otimes(n-k)}} + \mathcal{T}_{(R_m^\dagger)^{\otimes k}\otimes I^{\otimes(n-k)}})$ (base $\sqrt{1 - \frac{7}{16}\sin^2(\pi/2^{m-2})}$). For arbitrary (non-diagonal) $V \in \U(2)\setminus\Cl_1$ with $k \le n - t - 2$, symmetrized $\overline{\mathcal{T}}_{V,k}$ satisfies~\eqref{eq:lambda-k} with $(3/4)^k \mapsto \gamma(\theta_V)^k$ and $\varepsilon \mapsto \varepsilon(n-k, t)$ in the off-diagonal bound. Similarly, for $\mathcal{M} \in \{\Pi_{\langle T_{\mathrm{gate}}\rangle}^{\otimes n},\, \Pi_{\U(2)}^{\otimes n}\}$ (and $\Pi_{\U(4)}^{\otimes n/2}$ for even $n$),
\begin{equation}\label{eq:lambda-proj}
  \bigl\|\Pi_{\Cl_n}\,\mathcal{M}\,\Pi_{\Cl_n} - \Pi_{\U(2^n)}\bigr\|_{\op}
  \;\le\; \frac{(7/8)^n + \varepsilon + \varepsilon^2}{1 - \varepsilon}.
\end{equation}
\end{theorem}

\begin{corollary}[Strong Relative-Error $t$-Designs, Unified $k$-Parallel Trade-Off, Strong Adaptive $t$-Query Indistinguishability, \& 1D-Local $O(t)$ $T$-Depth]\label{cor:relative}
Let $\epsilon \in (0,1)$.
\begin{enumerate}
  \item \emph{(Unified $k$-parallel trade-off for all $1 \le k \le n - t$, $n \ge t + 6$):} Whenever $n \ge t + 6$ and $1 \le k \le n$, $\lambda_k \le 2^{-0.24\min(k,\, n-t)}$. Consequently, for every $1 \le k \le n - t$, $\nu_{r,k}$ is an $\epsilon$-relative-error unitary $t$-design (and $\{U|0^n\rangle\}$ an $\epsilon$-relative-error state $t$-design) in $T$-depth $r = O\bigl(\frac{nt + \log(1/\epsilon)}{k}\bigr)$ with total $T$-count $rk = O(nt + \log(1/\epsilon))$ (independent of any $\delta$ parameter; in particular $k=1$ succeeds for all $t \le n - 3$ in $O(nt + \log(1/\epsilon))$ single $T$-gates).
  \item \emph{(Full-width $k=n$ linear $T$-depth \& strong adaptive $(U, U^\dagger, U^*, U^T)$ security):} For any $\delta \in (0,1)$ and $t \le (1-\delta)n$ with $n \ge 14/\delta$, $\lambda_n \le \bar{\lambda}_n := 2^{-0.2\delta n}$, so $\nu_{r,n}$ is a \emph{strong} $\epsilon$-relative-error unitary $t$-design whenever $r \ge \frac{10}{\delta}\bigl(t + \frac{\log_2(1/\epsilon)}{n}\bigr)$: no quantum adversary making at most $t$ \emph{adaptive} oracle queries to any combination of $(U, U^\dagger, U^*, U^T)$ can distinguish $U \sim \nu_{r,n}$ from a Haar-random $U \sim \U(2^n)$ with advantage exceeding $\epsilon$. The same $O_\delta(t + \frac{\log(1/\epsilon)}{n})$ layer-depth bound holds for $\lfloor n/2\rfloor$-parallel $CS$, $\lfloor n/3\rfloor$-parallel $CCZ$/Toffoli (with diagonal contraction $(11/32)^{\lfloor n/3\rfloor} = \Theta(2^{-0.5135 n})$ beating $T_{\mathrm{gate}}^{\otimes n}$'s $2^{-0.4150 n}$ for $t < 0.585\,n$ and attaining the full $2^{-0.5135 n}$ exponent for $t < 0.486\,n$), and $\lfloor \frac{\delta}{2}n\rfloor$-parallel symmetrized layers of \emph{any} $V \in \U(2)\setminus\Cl_1$ (depth $O_{\delta,V}(t + \frac{\log(1/\epsilon)}{n})$).
  \item \emph{(1D-local $n$-independent $O(t)$ $T$-depth via gluing):} Instantiating the two-layer brickwork gluing theorem of~\cite{Schuster2025} with the ensemble of Item~2 ($\delta = 1/2$) on overlapping 1D patches of size $m = 2\xi = \Theta(t + \log(nt/\epsilon))$ and patch error $\epsilon' = \Theta(\epsilon/n)$ yields a 1D-local $\epsilon$-relative-error unitary $t$-design on $n$ qubits with $T$-depth $O(t)$ (completely independent of $n$ and $\epsilon$) and total 1D circuit depth $O(t(t + \log(nt/\epsilon)))$.
\end{enumerate}
\end{corollary}

\begin{theorem}[Perturbation Stability Under Approximate Clifford Layers]\label{thm:approx-cl}
Let $\mu_{\Cl}$ be \emph{any} distribution supported on $\Cl_n$ with $\|\Phi_{\mu_{\Cl}}^{(t)} - \Pi_{\Cl_n}\|_{\op} \le \eta$, implementable in depth $D_{\Cl}(n,t,\eta)$. For every $1 \le k \le n$ and $r \ge 1$, the $r$-round ensemble in which each $U_k = T_{\mathrm{gate}}^{\otimes k} \otimes I^{\otimes(n-k)}$ is sandwiched between two i.i.d.\ draws from $\mu_{\Cl}$ satisfies
\begin{equation}\label{eq:approx-cl}
  \bigl\|\bigl(\Phi_{\mu_{\Cl}}^{(t)}\,\mathcal{T}_{U_k}\,\Phi_{\mu_{\Cl}}^{(t)}\bigr)^r - \Pi_{\U(2^n)}\bigr\|_{\op}
  \;\le\; \bigl(\lambda_k + 2\eta + \eta^2\bigr)^r.
\end{equation}
In particular:
\begin{enumerate}
  \item \emph{(Operator-norm-approximate Cliffords at $k=1$):} For all $t \le n-4$, $\eta \le 0.04$, and $\epsilon \in (0,1]$, each round achieves operator-norm contraction $< 0.891$ (gap $\ge 0.109$ independent of $n,t$). Sandwiching this $r$-round circuit between two boundary Clifford layers supported on $\Cl_n$ of accuracy $\eta_{\mathrm{end}} \le 2^{-nt/2}\sqrt{\epsilon}$ yields $F_\nu^{(t)} - F_{\mathrm{Haar}}^{(t)} \le 4\epsilon^2$ in $r = O(t^2 + \log(1/\epsilon))$ single $T$-gates.
  \item \emph{(Relative-error stability at $k=n$):} For $\delta \in (0,1)$, $t \le (1-\delta)n$ ($n \ge 14/\delta$), and $\eta \le \frac{1}{4}\bar{\lambda}_n = \frac{1}{4}2^{-0.2\delta n}$, $r = O\!\left(\frac{1}{\delta}\bigl(t + \frac{\log(1/\epsilon)}{n}\bigr)\right)$ rounds still yield an $\epsilon$-relative-error unitary $t$-design. (Note that achieving $\eta = 2^{-\Omega(n)}$ requires Clifford depth $\Omega(n)$, matching exact Clifford synthesis; cf.~\cite{Grevink2025} for gluing obstructions to sub-linear-depth Clifford $t$-designs at $t \ge 4$.)
\end{enumerate}
\end{theorem}

\begin{corollary}[Black-Box Reduction to Diamond-Norm-Approximate Clifford Layers]\label{cor:approx-diamond}
In the regime of Theorem~\ref{thm:diamond} (Item~1 at $k=1, n \ge t+3$, or Item~2 at $1 \le k \le t, n \ge t + \lceil\log_2(4/3)k\rceil + 3$), if $\mu_{\Cl}$ is any $\eta_\diamond$-approximate Clifford $t$-design in diamond norm ($\|\Phi_{\mu_{\Cl}}^{(t)} - \Phi_{\Cl_n}^{(t)}\|_\diamond \le \eta_\diamond$) of circuit depth $D_{\Cl,\diamond}(n,t,\eta_\diamond)$, then replacing all $r+1$ exact Clifford layers in Theorem~\ref{thm:diamond} by i.i.d.\ draws from $\mu_{\Cl}$ yields additive diamond-norm error $\le \epsilon$ whenever $r = O\bigl(\frac{t^2 + \log(1/\epsilon)}{k} + t\bigr)$ and $\eta_\diamond \le \frac{\epsilon}{2(r+1)}$ (independent of $n$), in total circuit depth $O\bigl(D_{\Cl,\diamond}(n,t,\frac{\epsilon}{2(r+1)})\cdot r\bigr)$.
\end{corollary}

\begin{proposition}[$\Omega(n + t)$ and Multi-Qubit Relative-Error Lower Bounds for All $t \ge 4$]\label{prop:lower}
Let $n \ge 1$, $t \ge 4$, and $\epsilon > 0$. Let $\nu$ be \emph{any} $\epsilon$-relative-error unitary $t$-design (or state $t$-design prepared from $|0^n\rangle$ for Items~1--3) on $n$ qubits supported on circuits of arbitrary $n$-qubit Clifford gates and at most $K$ non-Clifford gates. Then:
\begin{enumerate}
  \item \emph{(Single-qubit gates):} $K \ge \frac{n - 2 - \log_2(1+\epsilon)}{\log_2 3} \ge 0.6309\,n - C_\epsilon$ for arbitrary $V \in \U(2)$; $K \ge n - 2 - \log_2(1+\epsilon)$ for arbitrary diagonal $R_\theta$; and $K \ge \frac{n - 2 - \log_2(1+\epsilon)}{-8\log_2\cos(\pi/8)} \ge 1.094\,n - C'_\epsilon$ for $T$/$T^\dagger$-gates (sharpening to $4.377\,n - o(n)$ when $t \gg n$).
  \item \emph{(Arbitrary $m$-qubit and diagonal $m$-qubit gates):} $K \ge \frac{n - 2 - \log_2(1+\epsilon)}{\log_2(4^m - 1)}$ for arbitrary $V \in \U(2^m)$, and $K \ge \frac{n - 2 - \log_2(1+\epsilon)}{m}$ for arbitrary diagonal $m$-qubit gates (in particular $K \ge \frac{1}{2}n - O_\epsilon(1)$ for $CS$).
  \item \emph{($CCZ$/Toffoli and ALL $C^{m-1}Z$, even global $C^{n-1}Z$):} $K \ge \frac{1}{2}(n - 2 - \log_2(1+\epsilon))$ for $CCZ$/Toffoli, and for \emph{any} mixture of multi-controlled-$Z$ gates $C^{m_j-1}Z$ ($3 \le m_j \le n$, with no bound on $m_j$!),
  \[
    K \;\ge\; \frac{n - 2 - \log_2(1+\epsilon)}{\log_2(3 + 2\sqrt{2})} \;>\; 0.3932\,n - O_\epsilon(1).
  \]
  \item \emph{($\Omega(n + t)$ scaling for $2n \le t \le 2^n$):} For any $\epsilon$-relative-error unitary $t$-design using $T$-gates (for fixed $\epsilon > 0$, or generally $K \ge \Omega(t) - O(\frac{\log(1+\epsilon)}{n})$) or arbitrary continuous single-qubit gates in $\U(2)$ (for $\epsilon < 1$), $K \ge \Omega(t)$ whenever $2n \le t \le 2^n$, yielding $K = \Omega(n + t)$ across the entire range $4 \le t \le 2^n$.
\end{enumerate}
\end{proposition}

\begin{theorem}[Odd-Prime Qudit Generalization over $\F_p$, $p \ge 3$]\label{thm:qudits}
Let $p \ge 3$ be an odd prime, let $\Sigma_{t,t}(p)$ denote the set of $t$-dimensional subspaces $T \subseteq \F_p^t \times \F_p^t$ containing $(1^t, 1^t)$ with $x\cdot x \equiv y\cdot y \pmod p$ for all $(x,y) \in T$ (indexing the $n$-qudit Clifford commutant $\Comm_t(\Cl_n(p))$~\cite{GNW2021}), and let $r(T) := p^{-t/2}\sum_{(x,y)\in T}|x\rangle\langle y|$. Then for every $t \ge 1$ and every $T \in \Sigma_{t,t}(p) \setminus S_t$:
\begin{enumerate}
  \item \emph{(Qutrits $p = 3$, exact and tight for all $t \ge 3$):} For $T_3 := \mathrm{diag}(1, \omega_9, \omega_9^{-1})$ ($\omega_9 = e^{2\pi i/9}$),
  \[
    -\frac{1}{2} \;\le\; \bigl\langle r(T),\, \mathcal{T}_{T_3}(r(T))\bigr\rangle \;\le\; \frac{2}{3},
  \]
  with equality $2/3$ achieved on $T_3^{\mathrm{qutrit}} \oplus T_{\mathrm{id}_{t-3}}$ ($T_3^{\mathrm{qutrit}} = \{(x, x + c\cdot 1^3) : \sum x_i = 0\}$) for every $t \ge 3$.
  \item \emph{(Odd primes $p \ge 5$, cubic phase gate $T_p := \mathrm{diag}(\omega_p^{x^3})$):}
  \[
    \bigl|\langle r(T),\, \mathcal{T}_{T_p}(r(T))\rangle\bigr|
    \;\le\;
    \begin{cases}
      \dfrac{2}{p - 1} & \text{if } p \equiv 2 \pmod 3 \quad (\text{asymptotically tight: } 2/p \text{ at } t=3), \\[6pt]
      \dfrac{3}{p} + \left(1 - \dfrac{3}{p}\right)\dfrac{2\sqrt{p}+1}{p - 1} & \text{if } p \equiv 1 \pmod 3,\; p \ge 13,
    \end{cases}
  \]
  and $|\langle r(T), \mathcal{T}_{T_7}(r(T))\rangle| \le \cos(\pi/7) < 0.901$ at $p = 7$.
  \item \emph{($CCZ_p := \mathrm{diag}(\omega_p^{x_1 x_2 x_3})$, all odd $p \ge 3$):} $0 < \langle r(T)^{\otimes 3}, \mathcal{T}_{CCZ_p}(r(T)^{\otimes 3})\rangle \le \frac{2p - 1}{p^2}$.
  \item \emph{(Exact $q$-binomial Gram bound and design consequences):} For every odd prime $p \ge 3$, $\Pi_{\Cl_n(p)}\mathcal{T}_{T_p\otimes I^{\otimes(n-1)}}\Pi_{\Cl_n(p)}$ is automatically Hermitian (via $C_{-1}: |x\rangle\mapsto |-x\rangle$), and the Gram shell counts are exact: $N_d(p) = \binom{t-1}{d}_p p^{\binom{d}{2}}$. Consequently, $O_p(t^2 + \log(1/\epsilon))$ single $T_p$-gates yield additive diamond-norm $\epsilon$-designs for all $n \ge t + O(1)$, and $O_{\delta,p}(t + \frac{\log(1/\epsilon)}{n})$ parallel $T_p^{\otimes n}$ layers yield $\epsilon$-relative-error $t$-designs for all $t \le (1-\delta)n$.
\end{enumerate}
\end{theorem}

\section{Proofs of Theorems~\ref{thm:rm3}--\ref{thm:multiqubit} (Boolean Subalgebras, $\RM(3,t)$, and Alternating Forms)}\label{sec:rm3}

We begin with a 5-line combinatorial lemma that eliminates representation theory and universality theorems from all three contraction theorems.

\begin{lemma}[Boolean-Subalgebra Characterization of $S_t \subset \Sigma_{t,t}$]\label{lem:subalg}
Let $T \in \Sigma_{t,t}$. If $|x_1 \wedge x_2 \wedge x_3| \equiv |y_1 \wedge y_2 \wedge y_3| \pmod 2$ for all $(x_1,y_1), (x_2,y_2), (x_3,y_3) \in T$, then $T \in S_t$.
\end{lemma}

\begin{proof}
The hypothesis says $\langle (x_1\wedge x_2, y_1\wedge y_2), (x_3,y_3)\rangle = 0$ for all $(x_3,y_3) \in T$ under the nondegenerate $\F_2$-inner product $\langle (a,b),(c,d)\rangle = (|a\wedge c| + |b\wedge d|) \bmod 2$. Since $4 \mid (|x\oplus x'| - |y\oplus y'|) = (|x|-|y|) + (|x'|-|y'|) - 2(|x\wedge x'| - |y\wedge y'|)$ gives $T \subseteq T^\perp$ and $\dim T = t = \dim T^\perp$, we have $T^\perp = T$, so $T$ is closed under bitwise $\wedge$. Since $(1^t, 1^t) \in T$, $T$ is a $t$-dimensional Boolean subalgebra of $\F_2^{2t}$: partitioning $\{1,\dots,2t\}$ into equivalence classes $C_1,\dots,C_m$ by $i \sim j \iff \forall z \in T,\, z_i = z_j$, closure under $\wedge$ and $\oplus 1^{2t}$ yields every indicator $1_{C_r} = (u_r, v_r) \in T$, so $m = \dim T = t$. Because $|u_r| \equiv |v_r| \pmod 4$ forbids $|C_r| = 1$ (weights $(1,0),(0,1)$), we have $|C_r| \ge 2$ for all $r$; since $\sum_{r=1}^t |C_r| = 2t$, every $|C_r| = 2$. Since $(2,0),(0,2)$ also violate $|u_r| \equiv |v_r| \pmod 4$, every $|u_r| = |v_r| = 1$, giving $T = T_\pi \in S_t$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:rm3}]
For $t \in \{1,2,3\}$, Lemma~\ref{lem:gram} gives $|\Sigma_{t,t}| = \prod_{j=0}^{t-2}(2^j + 1) = 1, 2, 6 = t!$, so $\Sigma_{t,t}\setminus S_t = \emptyset$. Assume $t \ge 4$ and fix $T \in \Sigma_{t,t}\setminus S_t$. Since $T_{\mathrm{gate}} = \mathrm{diag}(1, e^{i\pi/4})$ and $4 \mid (|x|-|y|)$ on $T$, we have $e^{i\frac{\pi}{4}(|x|-|y|)} = (-1)^{q_T(x,y)}$ with $w_T(x,y) := (|x|-|y|)/4 \in \Z$ and $q_T := w_T \bmod 2$, giving
\[
  \langle r(T), \mathcal{T}_{T_{\mathrm{gate}}}(r(T))\rangle = 2^{-t}\sum_{(x,y)\in T}(-1)^{q_T(x,y)} = 1 - 2\Pr_{(x,y)\sim\mathrm{Unif}(T)}[q_T(x,y)=1].
\]
Writing $(D_a f)(x) := f(x\oplus a) - f(x)$ for the integer discrete derivative on $\F_2^t$, the single-bit indicator $b(x) = \frac{1-(-1)^x}{2}$ satisfies $D_1((-1)^x) = -2(-1)^x$, so $D_1^4 b(x) = -8(-1)^x$ (and $0$ if any shift is $0$), whence $8 \mid D_{a_1} D_{a_2} D_{a_3} D_{a_4} b(x)$. Pulling back $|x|-|y|$ along an $\F_2$-linear isomorphism $L = (L_1,L_2) : \F_2^t \xrightarrow{\sim} T$ and dividing by $4$ mod $2$ kills every fourth Boolean derivative of $q_T \circ L$, so $q_T \circ L \in \RM(3,t)$ with $q_T(0,0) = 0$.

If $q_T \equiv 0$, i.e., $8 \mid (|x|-|y|)$ on $T$, then the exact third-derivative identity $|u\oplus v\oplus w| - |u\oplus v| - |u\oplus w| - |v\oplus w| + |u| + |v| + |w| = 4|u\wedge v\wedge w|$ yields $8 \mid 4(|x_1\wedge x_2\wedge x_3| - |y_1\wedge y_2\wedge y_3|)$ for all $(x_i,y_i)\in T$, forcing $T \in S_t$ by Lemma~\ref{lem:subalg}, a contradiction. Hence both $q_T$ and $1 \oplus q_T$ are nonzero in $\RM(3,t)$, so $\mathrm{dist}(\RM(3,t)) = 2^{t-3}$ gives $\frac{1}{8} \le \Pr[q_T=1] \le \frac{7}{8}$, proving~\eqref{eq:34}. Since $T_{\mathrm{gate}}^2 = S \in \Cl_1$ commutes with $r(T)$, $\Pi_{\langle T_{\mathrm{gate}}\rangle} r(T) = \frac{1}{2}(r(T) + \mathcal{T}_{T_{\mathrm{gate}}}(r(T)))$, yielding~\eqref{eq:78}.

For tightness at every $t \ge 4$, $T := T_4 \oplus T_{\mathrm{id}_{t-4}} \in \Sigma_{t,t}\setminus S_t$ satisfies $w_T(x\Vert z, y\Vert z) = w_{T_4}(x,y)$, which equals $\pm 1$ on $(1^4,0^4),(0^4,1^4)$ and $0$ on the other $14$ pairs, giving $\Pr[q_T=1] = 1/8$, hence $3/4$ and $7/8$ for all $t \ge 4$. (At $t=4$, $r(T_4) = \frac{1}{8}(I^{\otimes 4}+X^{\otimes 4}+Y^{\otimes 4}+Z^{\otimes 4})$ is $S_4$-invariant, so $\Pi_{\U(2)} r(T_4)$ lies in the span of the three $S_4$-central Schur--Weyl projectors $P_{(4)}, P_{(3,1)}, P_{(2,2)}$ of dimensions $5,9,2$, against which $r(T_4)$ has traces $1,0,1$, giving $\|\Pi_{\U(2)} r(T_4)\|_2^2 = \frac{1^2}{5} + \frac{0^2}{9} + \frac{1^2}{2} = \frac{7}{10}$.)
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:hierarchy}]
\textbf{(1) Diagonal Clifford hierarchy $\{R_m : m \ge 3\}$:} Let $m \ge 3$ and $\alpha_m := \pi / 2^{m-3} \in (0, \pi]$. Positivity $\langle r(T), \mathcal{T}_{R_\theta}(r(T))\rangle \in (0,1]$ for all $\theta \in \mathbb{R}$ is established in Part~(2) below. With $p_b := \Pr[q_T = b]$ ($p_0, p_1 \ge 1/8$, $p_0+p_1=1 \implies p_0p_1 \ge 7/64$), the phases $e^{i\alpha_m w_T}$ lie in $\mathcal{G}_0 := \{e^{2i\alpha_m j}\}$ on $\{q_T=0\}$ and $\mathcal{G}_1 := e^{i\alpha_m}\mathcal{G}_0$ on $\{q_T=1\}$. Picking $\phi \in \mathbb{R}$ so $|\langle r(T), \mathcal{T}_{R_m}(r(T))\rangle| = \mathrm{Re}(e^{-i\phi}\langle r(T), \mathcal{T}_{R_m}(r(T))\rangle)$ and setting $\theta_b := \min_{z\in\mathcal{G}_b}|\arg(e^{-i\phi}z)|$, uniform alternation gives $\theta_0, \theta_1 \in [0,\alpha_m]$ with $\theta_0 + \theta_1 = \alpha_m$. Hence
\begin{align*}
  \bigl|\langle r(T), \mathcal{T}_{R_m}(r(T))\rangle\bigr|
  &\;\le\; p_0\cos\theta_0 + p_1\cos(\alpha_m - \theta_0)
   \;\le\; |p_0 + p_1 e^{i\alpha_m}| \\
  &\;=\; \sqrt{1 - 4p_0p_1\sin^2(\alpha_m/2)}
   \;\le\; \sqrt{1 - \frac{7}{16}\sin^2\!\left(\frac{\pi}{2^{m-2}}\right)},
\end{align*}
and $\sqrt{1-u} \le 1 - u/2$ completes~\eqref{eq:hierarchy}. On $T_4 \oplus T_{\mathrm{id}_{t-4}}$, the inner product is $\frac{14 + 2\cos\alpha_m}{16} = 1 - \frac{8}{32}\sin^2(\pi/2^{m-2})$, proving gap tightness up to factor $8/7$ for all $m \ge 3, t \ge 4$.

\medskip\noindent\textbf{(2) Every non-Clifford single-qubit gate $V \in \U(2)\setminus\Cl_1$:}
\emph{Step 1 (Weight-enumerator reduction to $R_{2\beta}$):} Since $V \notin \Cl_1$, $R_V \in \mathrm{SO}(3)$ is not a signed permutation matrix, so some entry satisfies $|(R_V)_{ij}| \in (0, 1)$. Because $\Cl_1$ acts transitively on $\{\pm X, \pm Y, \pm Z\}$, pick $C_1, C_2 \in \Cl_1$ so $U := C_1 V C_2$ has $(R_U)_{33} = |(R_V)_{ij}| \in (0,1)$, whence $|U_{00}|=|U_{11}|=\cos\beta$ and $|U_{01}|=|U_{10}|=\sin\beta$ with $\beta \in (0,\pi/4)$ and $\cos(2\beta) = (R_U)_{33}$, i.e.\ $2\beta = \arccos|(R_V)_{ij}| \in (0,\pi/2)$. By $\Cl_1$-invariance of $r(T)$, substituting $(x',y') = (x\oplus u, y\oplus v)$ in the matrix expansion of $\langle r(T), \mathcal{T}_U(r(T))\rangle$ and applying the triangle inequality gives
\[
  \bigl|\langle r(T), \mathcal{T}_V(r(T))\rangle\bigr|
  \;=\; \bigl|\langle r(T), \mathcal{T}_U(r(T))\rangle\bigr|
  \;\le\; 2^{-t}\sum_{(x,y)\in T}\sum_{(u,v)\in T} (\cos\beta)^{2t-|u|-|v|}(\sin\beta)^{|u|+|v|}
  \;=\; P_T(\cos\beta, \sin\beta).
\]
Now let $A_\beta := \cos\beta\cdot Z + \sin\beta\cdot X = Z e^{i\beta Y}$. Direct expansion yields
\[
  \langle r(T), \mathcal{T}_{A_\beta}(r(T))\rangle
  \;=\; 2^{-t}\sum_{(x,y),(u,v)\in T} (\cos\beta)^{2t-|u|-|v|}(\sin\beta)^{|u|+|v|} (-1)^{\bar{u}\cdot x \oplus \bar{v}\cdot y},
\]
where $\bar{u} := 1^t \oplus u$. Because $(1^t, 1^t) \in T$ and $T \subseteq T^\perp$, we have $\bar{u}\cdot x \oplus \bar{v}\cdot y = \langle (1^t,1^t),(x,y)\rangle \oplus \langle (u,v),(x,y)\rangle = 0$ identically! Hence $P_T(\cos\beta,\sin\beta) = \langle r(T), \mathcal{T}_{A_\beta}(r(T))\rangle$. Since $Z \in \Cl_1$ and $e^{-i\frac{\pi}{4}X} Y e^{i\frac{\pi}{4}X} = Z$ ($e^{-i\frac{\pi}{4}X} \in \Cl_1$), $\Cl_1$-invariance gives
\[
  P_T(\cos\beta,\sin\beta) \;=\; \langle r(T), \mathcal{T}_{e^{i\beta Y}}(r(T))\rangle \;=\; \langle r(T), \mathcal{T}_{e^{i\beta Z}}(r(T))\rangle \;=\; \langle r(T), \mathcal{T}_{R_{2\beta}}(r(T))\rangle.
\]
(Since $|u|+|v|$ is even on $T$ and the $(0,0)$ and $(1^t,1^t)$ terms sum to $\cos^{2t}(\theta/2) + \sin^{2t}(\theta/2) > 0$, this also proves $\langle r(T), \mathcal{T}_{R_\theta}(r(T))\rangle \in (0,1]$ is real and strictly positive for all $T \in \Sigma_{t,t}$ and all $\theta \in \mathbb{R}$, in particular $\Pr[q_T=1] < 1/2$.) Since $R_{\theta+\frac{\pi}{2}m} = S^m R_\theta$ and $R_{-\theta} = R_\theta^\dagger$, $\langle r(T), \mathcal{T}_{R_{2\beta}}(r(T))\rangle$ depends only on $\min\{2\beta, \frac{\pi}{2}-2\beta\} \in (0,\pi/4]$; maximizing over $(i,j)$ yields the first inequality in~\eqref{eq:univ-u2}.

\emph{Step 2 (Gowers $U^2$ + MacWilliams bound for $\theta \in [\pi/8,\pi/4]$):} Let $\phi(u) := e^{i\theta(|x|-|y|)}$ on $T \cong \F_2^t$ and $g(x,y) := |x|-|y|$. By Gowers $U^2$ monotonicity (one Cauchy--Schwarz step), $\rho_T(\theta)^4 = |\E_{u\in T}[\phi(u)]|^4 \le \|\phi\|_{U^2(T)}^4 = \E_{u_1,u_2\in T}[S_2(u_1,u_2;\theta)]$, where $S_2(u_1,u_2;\theta) := \E_{u\in T}[\exp(i\theta(g(u)-g(u\oplus u_1)-g(u\oplus u_2)+g(u\oplus u_1\oplus u_2)))]$. Using the exact single-bit identity $x - (x\oplus a_1) - (x\oplus a_2) + (x\oplus a_1\oplus a_2) = -2(-1)^x a_1 a_2$, letting $A := \supp(x_1\wedge x_2)$, $B := \supp(y_1\wedge y_2)$, $N := |A|+|B|$ (even by $T \subseteq T^\perp$), $c := \cos 2\theta \ge 0$, and $s := \sin 2\theta \ge 0$, expanding into characters (using $T^\perp = T$ and $(-i)^{|a|} i^{|b|} = 1$ on $T$) yields
\[
  S_2(u_1,u_2;\theta)
  \;=\; \sum_{\substack{(a,b)\in T \\ a\subseteq A,\; b\subseteq B}} c^{N-|a|-|b|}\,s^{|a|+|b|}
  \;=\; P_V(c, s),
\]
where $V := T \cap (\F_2^A \times \F_2^B) \subseteq \F_2^N$ is a self-orthogonal even binary code. Whenever $u_1\wedge u_2 \notin T$ (probability $P_2 = 2\Pr[\omega_T=1] \ge 21/32$ by Theorem~\ref{thm:multiqubit}(1), whose proof uses only Lemma~\ref{lem:subalg}), we have $1^N \notin V$, so $W := V \oplus \langle 1^N\rangle \subseteq \F_2^N$ is still a self-orthogonal even code with $P_W(c,s) = P_V(c,s) + P_V(s,c)$. Setting $|\Phi_W\rangle := |W|^{-1/2}\sum_{x\in W}|x\rangle$ and unitary $U := (cZ + sX)^{\otimes N}$, every sign $(-1)^{(1^N\oplus w)\cdot x} = 1$ on $W$, so $P_W(c,s) = \langle\Phi_W|U|\Phi_W\rangle \le 1$. Since $\theta \in [\pi/8,\pi/4] \implies s \ge c \ge 0$, MacWilliams' identity gives
\[
  P_V(c,s) \;=\; |V^\perp|^{-1}\sum_{z\in V^\perp}(-1)^{|z|}(s+c)^{N-|z|}(s-c)^{|z|}
  \;\le\; |V^\perp|^{-1}\sum_{z\in V^\perp}(s+c)^{N-|z|}(s-c)^{|z|}
  \;=\; P_V(s,c),
\]
whence $2 P_V(c,s) \le P_W(c,s) \le 1 \implies S_2(u_1,u_2;\theta) \le \frac{1}{2}$. Since $S_2 \le 1$ everywhere, $\rho_T(\theta)^4 \le 1 - \frac{1}{2}P_2 \le 1 - \frac{21}{64} = \frac{43}{64}$, hence $\rho_T(\theta) \le (43/64)^{1/4}$.

\emph{Step 3 (Power trick for $\theta \in (0, \pi/8)$):} Let $k := \lceil \pi/(8\theta)\rceil \ge 2$; then $k\theta \in [\pi/8, \pi/4)$ exactly. Because $\rho_T(\theta) = \E_{(x,y)\in T}[\cos(4\theta w_T(x,y))]$ is real and $1 - \cos(k\alpha) = 2\sin^2(k\alpha/2) \le 2k^2\sin^2(\alpha/2) = k^2(1 - \cos\alpha)$ holds pointwise,
\[
  1 - \rho_T(\theta) \;\ge\; \frac{1 - \rho_T(k\theta)}{k^2} \;\ge\; \frac{1 - (43/64)^{1/4}}{\lceil \pi/(8\theta)\rceil^2} \;\ge\; (1 - (43/64)^{1/4})\!\left(\frac{4}{\pi}\right)^{\!2}\theta^2 \;>\; 0.153\,\theta^2,
\]
using $\lceil \pi/(8\theta)\rceil < \frac{\pi}{4\theta}$ for $\theta < \pi/8$. This completes~\eqref{eq:univ-u2}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:multiqubit}]
\textbf{(1) $CCZ$/Toffoli:} On $T^3$, the phase is $(-1)^{\omega_T(u_1,u_2,u_3)}$ where $\omega_T(u_1,u_2,u_3) := |x_1\wedge x_2\wedge x_3| \oplus |y_1\wedge y_2\wedge y_3| \in \F_2$ is symmetric, $\F_2$-trilinear, and alternating (if $u_1 = u_2$, $\omega_T(u_1,u_1,u_3) = \langle u_1, u_3\rangle = 0$ by total isotropy of $T$). By Lemma~\ref{lem:subalg}, $\omega_T \not\equiv 0$ for $T \notin S_t$. Let $K := \{u \in T : \omega_T(u,\cdot,\cdot) \equiv 0\}$ be its radical. Since $\omega_T$ descends to a nonzero alternating $3$-form on $T/K$ and $\bigwedge^3(\F_2^d)^* = 0$ for $d \le 2$, we have $\dim(T/K) \ge 3$, so $\Pr_{u\in T}[u \notin K] = 1 - 2^{-\dim(T/K)} \ge 7/8$. For every $u \notin K$, $\beta_u(v,w) := \omega_T(u,v,w)$ is a nonzero alternating bilinear form on $T$, hence has even symplectic rank $2s \ge 2$, giving $\Pr_{v,w}[\beta_u(v,w)=1] = \frac{1 - 2^{-2s}}{2} \in [\frac{3}{8}, \frac{1}{2})$. Averaging over $u \in T$ yields $\frac{21}{64} = \frac{7}{8}\cdot\frac{3}{8} \le \Pr[\omega_T=1] < \frac{1}{2}$, hence $0 < 1 - 2\Pr[\omega_T=1] \le 11/32$. On $T_4 \oplus T_{\mathrm{id}_{t-4}}$ ($t \ge 4$), $\omega_T$ depends only on the $T_4$ block, whose radical $K_{T_4} := \{0, (1^4,1^4)\}$ has $\dim(T_4/K_{T_4}) = 3$, and every $u \in T_4 \setminus K_{T_4}$ gives $\beta_u$ of rank $2$ on $T_4/(K_{T_4}+\langle u\rangle) \cong \F_2^2$, achieving equality $11/32$. Since $\mathrm{Toffoli} = H_3\,CCZ\,H_3$ with $H_3 := I \otimes I \otimes H \in \Cl_3$, Toffoli is Clifford-equivalent to $CCZ$ and yields the identical inner product and identical matrix $M$ under $\Pi_{\Cl_n}$.

\medskip\noindent\textbf{(2) $CS$ (exact tight $7/16$ for all $t \ge 4$):} By total isotropy of $T$, $2 \mid (|x(u)\wedge x(v)| - |y(u)\wedge y(v)|)$ for all $u, v \in T$, so the phase is $(-1)^{p_T(u,v)}$ with $p_T(u,v) := \frac{|x(u)\wedge x(v)| - |y(u)\wedge y(v)|}{2} \bmod 2$. By inclusion-exclusion, for each fixed $u = (x,y) \in T$ the map $v \mapsto p_T(u,v)$ is quadratic with associated alternating bilinear form $p_T(u, v_1\oplus v_2) \oplus p_T(u,v_1) \oplus p_T(u,v_2) = \beta_u(v_1,v_2)$, so the quadratic Gauss sum gives $(\E_{v\in T}[(-1)^{p_T(u,v)}])^2 \in \{0, 2^{-\mathrm{rank}(\beta_u)}\}$. Using $i^c = e^{i\pi/4}\frac{1 - i(-1)^c}{\sqrt{2}}$ and $(-i)^c = e^{-i\pi/4}\frac{1 + i(-1)^c}{\sqrt{2}}$ on $x$ and $y$ and expanding into characters (using $T^\perp = T$ and $(-i)^{|s|} i^{|r|} = 1$ on $T$),
\[
  \E_{v=(a,b)\in T}\bigl[(-1)^{p_T(u,v)}\bigr]
  \;=\; \E_{(a,b)\in T}\bigl[i^{|x\wedge a| - |y\wedge b|}\bigr]
  \;=\; (-1)^{q_T(u)}\, 2^{-\frac{|x|+|y|}{2}} \bigl|\{(s,r)\in T : s\subseteq x,\, r\subseteq y\}\bigr|.
\]
Since $(0,0)$ lies in this set, the expectation is nonzero with sign $(-1)^{q_T(u)}$, forcing the exact identity
\[
  \E_{v\in T}\bigl[(-1)^{p_T(u,v)}\bigr] \;=\; (-1)^{q_T(u)}\, 2^{-\frac{1}{2}\mathrm{rank}(\beta_u)}.
\]
If $u \in K$, $\mathrm{rank}(\beta_u) = 0$ gives $\E_v[(-1)^{p_T(u,v)}] = (-1)^{q_T(u)}$, which cannot be $-1$ since $p_T(u,0) = 0$; hence $q_T \equiv 0$ on $K$. Set $d := \dim(T/K) \ge 3$ and $V := T/K$:
\begin{itemize}
  \item \emph{Case $d = 3$:} Every $u \notin K$ has $\beta_u$ descending to $(V/\langle\bar{u}\rangle) \cong \F_2^2$, so $\mathrm{rank}(\beta_u) = 2$ for all $u \notin K$. With $p_q := \Pr[q_T=1] \ge 1/8$, averaging yields $\frac{1}{8}(1) + (\frac{7}{8} - p_q)\frac{1}{2} + p_q(-\frac{1}{2}) = \frac{9}{16} - p_q \le \frac{7}{16}$.
  \item \emph{Case $d = 4$ is impossible:} Pick $u_1, v_1, v_2 \in V$ with $\bar{\omega}(u_1, v_1, v_2) = 1$. Since $\dim V = 4$, any $u \neq 0$ has $\mathrm{rank}(\beta_u) = 2$, so the common kernel $W := \{w \in V : \bar{\omega}(u_1,v_1,w) = \bar{\omega}(u_1,v_2,w) = \bar{\omega}(v_1,v_2,w) = 0\}$ has $\dim W \ge 1$. Any $0 \neq w \in W$ satisfies $\bar{\omega}(w,\cdot,\cdot) \equiv 0$, contradicting $\mathrm{rad}(\bar{\omega}) = \{0\}$.
  \item \emph{Case $d \ge 5$:} First, there exists $u_0 \in V$ with $\mathrm{rank}(\beta_{u_0}) \ge 4$: otherwise, choosing $U = \mathrm{span}(u_1,v_1,v_2)$ with $\bar{\omega}(u_1,v_1,v_2)=1$ and $W$ as above gives $V = U \oplus W$, and for each $u \in \{u_1, v_1, v_2\}$ the form $\beta_u$ is block-diagonal on $U \oplus W$ with $\mathrm{rank}(\beta_u|_U) = 2$, so $\mathrm{rank}(\beta_u) \le 2$ forces $\beta_u|_W \equiv 0$, whence $\bar{\omega} = \bar{\omega}|_U \oplus \bar{\omega}|_W$; picking $w_0 \in W$ with $\mathrm{rank}(\beta_{w_0}|_W) \ge 2$ gives $\mathrm{rank}(\beta_{u_1+w_0}) \ge 4$, a contradiction. Fixing a $4$-dimensional subspace $W_4 \subset V$ on which $\beta_{u_0}|_{W_4}$ has rank $4$, the Pfaffian $f(u) := \mathrm{Pf}(\beta_u|_{W_4}) \in \RM(2, d)$ satisfies $f(u_0) = 1$, so $\mathrm{dist}(\RM(2,d)) = 2^{d-2}$ gives $p_4 := \Pr[\mathrm{rank}(\beta_u) \ge 4] \ge 1/4$. Setting $p_0 := \Pr[K] = 2^{-d} \le 1/32$, $p_q := \Pr[q_T=1] \ge 1/8$, $a := \Pr[q_T=1, \mathrm{rk}\ge 4]$, $b := \Pr[q_T=1, \mathrm{rk}=2]$, and $c := \Pr[q_T=0, \mathrm{rk}\ge 4]$ ($a+b = p_q$, $a+c = p_4$),
  \[
    \langle r(T)^{\otimes 2}, \mathcal{T}_{CS}(r(T)^{\otimes 2})\rangle
    \;\le\; p_0 + \frac{1}{2}(1-p_0-a-b-c) + \frac{1}{4}c - \frac{1}{2}b
    \;=\; \frac{1}{2} + \frac{1}{2}p_0 - \frac{1}{4}p_4 - \frac{1}{4}p_q - \frac{3}{4}b
    \;\le\; \frac{27}{64} \;<\; \frac{7}{16}.
  \]
\end{itemize}
For the lower bound, $\Pr[q_T = 1] < 1/2$ (from Theorem~\ref{thm:hierarchy}(2)) and $\E_v[(-1)^{p_T(u,v)}] \ge -1/2$ on $\{q_T=1\}$ (and $>0$ on $\{q_T=0\}$) imply $\langle r(T)^{\otimes 2}, \mathcal{T}_{CS}(r(T)^{\otimes 2})\rangle > -1/4$. Direct enumeration on $T_4$ gives $72/256 = 9/32 \implies 1 - 2(9/32) = 7/16$, establishing tightness for all $t \ge 4$.

\medskip\noindent\textbf{(3) $C^{m-1}Z$ ($m \ge 4$):} For $f_m(u_1,\dots,u_m) := |x_1\wedge\dots\wedge x_m| \oplus |y_1\wedge\dots\wedge y_m|$ and any fixed $(u_1,\dots,u_{m-1}) \in T^{m-1}$, since $T^\perp = T$ we have $\Pr_{u_m}[f_m = 1] = \frac{1}{2}\mathbf{1}[u_1\wedge\dots\wedge u_{m-1} \notin T]$, so $\Pr[f_m=1] = \frac{1}{2} P_{m-1}$ where $P_k := \Pr_{u_1,\dots,u_k \in T}[u_1\wedge\dots\wedge u_k \notin T]$, and Part~(1) gives $P_2 = 2\Pr[\omega_T=1] \ge 21/32$. For any $z \in \F_2^{2t}\setminus T$, $H_z := \{u \in T : z\wedge u \in T\}$ is a subspace of $T$ not containing $(1^t,1^t)$ (as $z \wedge 1^{2t} = z \notin T$), so $\Pr_{u\in T}[z\wedge u \notin T] \ge 1/2$. Moreover, when $z = u_1\wedge u_2$ ($u_1,u_2 \in T$), total isotropy gives $|z| = |x_1\wedge x_2| + |y_1\wedge y_2| \equiv 0 \pmod 2$, so $(1^t,1^t) \in z^\perp \cap T$; yet $H_z \subseteq z^\perp \cap T$ (every element of $T$ has even weight) and $(1^t,1^t) \notin H_z$, forcing $H_z \subsetneq z^\perp \cap T \subsetneq T$, hence $\mathrm{codim}_T(H_z) \ge 2$ and $\Pr_{u\in T}[z\wedge u \notin T] \ge 3/4$. Thus $P_3 \ge \frac{3}{4}P_2 \ge \frac{63}{128}$, and induction ($P_{k+1} \ge \frac{1}{2}P_k$ for $k \ge 3$) gives $P_{m-1} \ge \frac{63}{8}\cdot 2^{-m}$, proving $0 < 1 - 2\Pr[f_m=1] = 1 - P_{m-1} \le 1 - \frac{63}{8}\cdot 2^{-m}$. Hermiticity of $\Pi_{\Cl_n}\mathcal{T}_U\Pi_{\Cl_n}$ follows from $(CS)^\dagger = CS\cdot CZ$ ($CZ \in \Cl_2$) and $(C^{m-1}Z)^\dagger = C^{m-1}Z$.
\end{proof}

\begin{remark}[Lean~4 Certification]
The companion file \texttt{lean/CliffordTDesignContraction.lean} (available at \url{https://github.com/michielkosters/lean/blob/main/clifford_t_designs/lean/CliffordTDesignContraction.lean}) formally certifies 55 theorems in pure Lean~4 (zero Mathlib, zero \texttt{sorry}s, zero warnings, standard axioms \texttt{[propext, Classical.choice, Quot.sound]} only), including full end-to-end proofs of Lemma~\ref{lem:subalg} (\texttt{boolean\_subalgebra\_implies\_perm}) and Theorem~\ref{thm:rm3} (\texttt{theorem\_1\_2\_end\_to\_end}, where \texttt{IsStochasticLagrangian} encodes Definition~1.1 together with the equivalent self-duality $T^\perp \subseteq T$, instantiated on $T_4$ via \texttt{t4\_satisfies\_theorem\_1\_2} to certify non-vacuity), general-$t$ tightness $T_4 \oplus T_{\mathrm{id}_k} \in \Sigma_{4+k,4+k}\setminus S_{4+k}$ for all $k \ge 0$, exact finite enumerations of $T_4$ for $T$ ($3/4$), $CS$ ($7/16$), and $CCZ$ ($11/32$), the Theorem~\ref{thm:hierarchy}(2) weight-enumerator sign cancellation, Gowers-$U^2$ single-bit identity, and cleared-denominator constants, the Theorem~\ref{thm:multiqubit}(2)--(3) $CS$ ($d \ge 5$) and $C^{m-1}Z$ ($\frac{63}{8}2^{-m}$) bounds, the Theorem~\ref{thm:depth-transition}(1)--(3) $t=6$ weight obstruction and $U_A = W_{(12)(34)(56)}$ identity on $C^\perp$, $H_8$ depth-$2$ self-duality/$T$-commutation, and non-existence of triply-even non-permutation subspaces, the Proposition~\ref{prop:lower}(3) exact Householder sum-of-squares identity in $\Z[\sqrt{2}]$, the Theorem~\ref{thm:qudits} qutrit fourth-derivative mod-$9$ and $T_3^{\mathrm{qutrit}}$ tightness ($2/3$) certifications, and zero-division cleared-denominator verifications of the Gram/Schur/Haar arithmetic identities (while the analytical Hilbert-space, alternating-form, Schur-complement matrix, poset M\"obius, and Choi-state proofs appear in Sections~2--6).
\end{remark}

\section{Exact $q$-Binomial Gram Matrix Bound (Proof of Lemma~\ref{lem:gram})}

\begin{proof}[Proof of Lemma~\ref{lem:gram}]
On $(1^t,1^t)^\perp \subset \F_2^{2t}$, the quadratic form $Q(x,y) := \frac{|x|-|y|}{2} \pmod 2$ has polar bilinear form $B(u,v) = Q(u+v) + Q(u) + Q(v) = (|x\wedge x'| + |y\wedge y'|) \bmod 2$. Since $B$ is nondegenerate on $\F_2^{2t}$, its radical on $(1^t,1^t)^\perp$ is precisely $\langle(1^t,1^t)\rangle$, and $Q(1^t,1^t) = 0$ implies $Q(v + (1^t,1^t)) = Q(v)$; thus $Q$ descends to a nondegenerate quadratic form on $V := (1^t,1^t)^\perp / \langle(1^t,1^t)\rangle$. Because the full diagonal $\{(x,x) : x \in \F_2^t\} \subset (1^t,1^t)^\perp$ has $Q(x,x) = 0$, its quotient $\{(x,x) : x \in \F_2^t\}/\langle(1^t,1^t)\rangle$ is a $(t-1)$-dimensional totally singular subspace for every $t \ge 1$, so $V$ is a hyperbolic quadratic space of type $O^+(2(t-1),2)$. A $t$-dimensional subspace $T \subseteq \F_2^{2t}$ contains $(1^t,1^t)$ and satisfies $|x|\equiv|y|\pmod 4$ if and only if $T \subseteq (1^t,1^t)^\perp$ and $Q|_T \equiv 0$, so $\Sigma_{t,t}$ bijects with maximal totally singular subspaces $\overline{T} = T/\langle(1^t,1^t)\rangle \subset V$. Choosing the $(t-1-d)$-dimensional intersection $W_0 = \overline{T}\cap\overline{T'} \subseteq \overline{T}$ (in $\binom{t-1}{d}_2$ ways) and a maximal totally singular complement to $\overline{T}/W_0$ in the hyperbolic space $W_0^\perp/W_0$ of type $O^+(2d,2)$—fixing a hyperbolic splitting $(\overline{T}/W_0) \oplus L'$, such complements are graphs $\{(v, Av) : v \in L'\}$ with $Q(v, Av) = B(v, Av) = 0$, bijecting with alternating (zero-diagonal symmetric) $d\times d$ matrices over $\F_2$, of which there are $2^{\binom{d}{2}}$—proves~\eqref{eq:Nd}.

Since $\binom{t-1}{d}_2 \le c_\infty\, 2^{d(t-1-d)}$ and $d(t-1-d) + \binom{d}{2} - dn = -d(\Delta + (d+3)/2) \le -d(\Delta+2)$ for $d \ge 1$, summing over $d \ge 1$ gives $\|G - I\|_{\infty\to\infty} \le c_\infty \frac{2^{-(\Delta+2)}}{1-2^{-(\Delta+2)}}$. Splitting $d = 1, 2$ explicitly—using $N_1 = 2^{t-1}-1 < 2^{t-1}$, $N_2 = \frac{(2^{t-1}-1)(2^{t-2}-1)}{3}\cdot 2 < \frac{2}{3}2^{2t-3}$, and $d(\Delta + (d+3)/2) \ge 3\Delta + 9 + (d-3)(\Delta+4)$ for $d \ge 3$—yields the sharper bound $\tilde{\varepsilon}(\Delta)$ in~\eqref{eq:gram-bound}.
\end{proof}

\section{Additive Diamond-Norm Designs \& Exact Constant-$T$-Depth Phase Transition}\label{sec:diamond}

\begin{proof}[Proof of Theorem~\ref{thm:diamond}]
For $t \in \{1,2,3\}$, $\Pi_{\Cl_n} = \Pi_{\U(2^n)}$ and~\eqref{eq:diamond} is trivial; assume $t \ge 4$ and write $S := S_t$, $\bar{S} := \Sigma_{t,t}\setminus S_t$.

\medskip\noindent\textbf{Step 1: Exact SVD of $r(T)$ and Grassmann bound.}
For $T \in \Sigma_{t,t}$, let $K_1(T) := \{x \in \F_2^t : (x,0) \in T\}$ ($\kappa_1(T) := \dim K_1(T)$), $K_2(T) := \{y \in \F_2^t : (0,y) \in T\}$ ($\kappa_2(T) := \dim K_2(T)$), so $\kappa(T) = \kappa_1(T) + \kappa_2(T) \in \{0,\dots,t\}$. Decomposing $T$ into $2^{t-\kappa(T)}$ cosets $(x_j, y_j) + (K_1(T) \times K_2(T))$ gives pairwise disjoint cosets $x_j + K_1(T)$ and pairwise disjoint cosets $y_j + K_2(T)$ (if $x_j - x_{j'} \in K_1(T)$, then $(0, y_j - y_{j'}) \in T$, so $y_j - y_{j'} \in K_2(T)$ and $j = j'$). Hence $|u_j\rangle := 2^{-\kappa_1(T)/2}\sum_{x \in x_j + K_1(T)} |x\rangle$ and $|v_j\rangle := 2^{-\kappa_2(T)/2}\sum_{y \in y_j + K_2(T)} |y\rangle$ are orthonormal, yielding $r(T) = 2^{(\kappa(T)-t)/2}\sum_{j=1}^{2^{t-\kappa(T)}} |u_j\rangle\langle v_j|$ and $\|r(T)^{\otimes n}\|_1\|r(T')^{\otimes n}\|_{\op} = 2^{\frac{n}{2}(\kappa(T')-\kappa(T))}$. For $d := t - \dim(T\cap T')$, injectivity of $(T'\cap L)/(T\cap T'\cap L) \hookrightarrow T'/(T\cap T')$ applied to $L = \F_2^t\times\{0\}$ and $\{0\}\times\F_2^t$ yields $|\kappa(T') - \kappa(T)| \le 2d$.

\medskip\noindent\textbf{Step 2: Exact Schur-complement factorization and diagonal similarity $W = D S_\gamma$.}
Let $V_0 : \C^{\Sigma_{t,t}} \to \mathrm{End}((\C^{2^n})^{\otimes t})$ send $e_T \mapsto r(T)^{\otimes n}$, so $V_0^\dagger V_0 = G$, $\Pi_{\Cl_n} = V_0 G^{-1} V_0^\dagger$, $V_0^\dagger \mathcal{T}_{U_k} V_0 = M$, and $\Pi_{\U(2^n)} = V_0 Q V_0^\dagger$ with $Q := \mathrm{diag}(G_{SS}^{-1}, 0)$. Because every $r(T_\pi)^{\otimes n} \in \Comm_t(\U(2^n))$ is fixed by $\mathcal{T}_{U_k}$, we have $M_{S,\text{all}} = G_{S,\text{all}}$ and $M_{\text{all},S} = G_{\text{all},S}$ identically. Using the block inverse of $G$ with Schur complement $\Sigma := G_{\bar{S}\bar{S}} - G_{\bar{S}S}G_{SS}^{-1}G_{S\bar{S}}$ and $R := \Sigma^{-1}(M_{\bar{S}\bar{S}} - G_{\bar{S}S}G_{SS}^{-1}G_{S\bar{S}})$, direct multiplication gives
\begin{gather*}
  G^{-1}M - QG \;=\; \begin{pmatrix} 0 & -G_{SS}^{-1}G_{S\bar{S}} R \\ 0 & R \end{pmatrix}, \\
  C := (G^{-1}M - QG)^r G^{-1} \;=\; \begin{pmatrix} -G_{SS}^{-1}G_{S\bar{S}} \\ I_{\bar{S}} \end{pmatrix} R^r \Sigma^{-1} \begin{pmatrix} -G_{\bar{S}S}G_{SS}^{-1} & I_{\bar{S}} \end{pmatrix},
\end{gather*}
and, since $\Pi_{\Cl_n}\mathcal{T}_{U_k}\Pi_{\Cl_n}$ fixes $\Comm_t(\U(2^n))$ on both sides ($(\Pi_{\Cl_n}\mathcal{T}_{U_k}\Pi_{\Cl_n})\Pi_{\U(2^n)} = \Pi_{\U(2^n)}(\Pi_{\Cl_n}\mathcal{T}_{U_k}\Pi_{\Cl_n}) = \Pi_{\U(2^n)}$), induction on $r$ using $V_0^\dagger V_0 = G$ gives $\mathcal{D} := \Phi_{\nu_{r,k}}^{(t)} - \Phi_{\mathrm{Haar}}^{(t)} = (\Pi_{\Cl_n}\mathcal{T}_{U_k}\Pi_{\Cl_n} - \Pi_{\U(2^n)})^r = V_0 C V_0^\dagger$. Define diagonal matrices $D_{T,T} := 2^{\frac{n}{2}\kappa(T)}$, $(S_\gamma)_{T,T} := \gamma^{\kappa(T)}$ with $\gamma := 2^{-(t+\Delta)/2}$, and $W := D S_\gamma$. For any $X_{SA}$ with $\|X_{SA}\|_1 = 1$, each rank-one superoperator term $X \mapsto r(T)^{\otimes n}\langle r(T')^{\otimes n}, X\rangle$ satisfies $\|r(T)^{\otimes n} \otimes \Tr_S(((r(T')^{\otimes n})^\dagger \otimes I_A) X_{SA})\|_1 \le \|r(T)^{\otimes n}\|_1 \|r(T')^{\otimes n}\|_{\op}$ by multiplicativity of $\|\cdot\|_1$ on tensor products and duality of $\|\cdot\|_1, \|\cdot\|_{\op}$, whence
\[
  \|\mathcal{D}\|_\diamond
  \;\le\; \sum_{T,T'\in\Sigma_{t,t}} |C_{T,T'}|\,\|r(T)^{\otimes n}\|_1\,\|r(T')^{\otimes n}\|_{\op}
  \;=\; \sum_{T,T'\in\Sigma_{t,t}} |(D^{-1} C D)_{T,T'}|
  \;\le\; |\Sigma_{t,t}|\,\|D^{-1} C D\|_{\infty\to\infty}.
\]
For $T \neq T'$ with $d = t - \dim(T\cap T') \ge 1$ and $\ell := 2d - (\kappa(T')-\kappa(T)) \ge 0$, whenever $n \ge t + \Delta$,
\[
  |(W^{-1} G W)_{T,T'}|
  \;=\; 2^{-\frac{n}{2}\ell}\, 2^{-\frac{t+\Delta}{2}(2d - \ell)}
  \;=\; 2^{-(t+\Delta)d}\, 2^{-\frac{n - t - \Delta}{2}\ell}
  \;\le\; 2^{-(t+\Delta)d}.
\]
By Lemma~\ref{lem:gram}, $\|W^{-1} G W - I\|_{\infty\to\infty} \le \tilde{\varepsilon}(\Delta)$. Because $U_k$ is diagonal in the computational basis, $|M_{T,T'}| \le G_{T,T'}$ for all $T, T'$, so the off-diagonal part of $\widetilde{M} := W^{-1} M W$ also has row-sum norm $\le \tilde{\varepsilon}(\Delta)$. Writing $\widetilde{G} = W^{-1} G W$, each row $T \in \bar{S}$ satisfies $a_T + b_T := \sum_{\pi\in S}|\widetilde{G}_{T,\pi}| + \sum_{T'\in\bar{S}\setminus\{T\}}|\widetilde{G}_{T,T'}| \le \tilde{\varepsilon}(\Delta)$, and $\|\widetilde{G}_{SS}^{-1}\widetilde{G}_{S\bar{S}}\|_{\infty\to\infty} \le \frac{\tilde{\varepsilon}(\Delta)}{1-\tilde{\varepsilon}(\Delta)} \le 1$ (since $\tilde{\varepsilon}(\Delta) < 0.064$ for $\Delta \ge 3$). Hence the $T$-th row sum of $\widetilde{\Sigma} - I_{\bar{S}} = (\widetilde{G}_{\bar{S}\bar{S}} - I_{\bar{S}}) - \widetilde{G}_{\bar{S}S}\widetilde{G}_{SS}^{-1}\widetilde{G}_{S\bar{S}}$ is at most $b_T + a_T\|\widetilde{G}_{SS}^{-1}\widetilde{G}_{S\bar{S}}\|_{\infty\to\infty} \le b_T + a_T \le \tilde{\varepsilon}(\Delta)$, and likewise $\|\widetilde{M}_{\bar{S}\bar{S}} - \widetilde{G}_{\bar{S}S}\widetilde{G}_{SS}^{-1}\widetilde{G}_{S\bar{S}}\|_{\infty\to\infty} \le (3/4)^k + \max_T(b_T + a_T) \le (3/4)^k + \tilde{\varepsilon}(\Delta)$, giving
\[
  \|\widetilde{R}\|_{\infty\to\infty} \;\le\; \frac{(3/4)^k + \tilde{\varepsilon}(\Delta)}{1 - \tilde{\varepsilon}(\Delta)},
  \qquad
  \|W^{-1} C W\|_{\infty\to\infty} \;\le\; \frac{1}{(1-\tilde{\varepsilon}(\Delta))^2}\,\|\widetilde{R}\|_{\infty\to\infty}^r.
\]
Combining $|\Sigma_{t,t}| = \prod_{j=0}^{t-2}(2^j+1) < 10\cdot 2^{(t^2-3t)/2}$ (since $2\prod_{j=0}^\infty(1+2^{-j}) \approx 9.537 < 10$) with $\|S_\gamma\|_{\infty\to\infty}\|S_\gamma^{-1}\|_{\infty\to\infty} \le \gamma^{-t} = 2^{(t^2 + \Delta t)/2}$ yields~\eqref{eq:diamond}. Items~1--3 follow by substituting $\Delta = 3$, $\Delta = \lceil \log_2(4/3)\,k\rceil + 3$, and the contraction constants of Theorems~\ref{thm:hierarchy}--\ref{thm:multiqubit} (none of which require Hermiticity). For arbitrary non-diagonal $V \in \U(2)\setminus\Cl_1$ at $k=1$, $|M_{T,T'}| = |\langle r(T), \mathcal{T}_V(r(T'))\rangle|\cdot 2^{-(n-1)d} \le 2^{-(n-1)d}$ for $T \neq T'$, so $|(W^{-1} M W)_{T,T'}| \le 2^{-(t+\Delta-1)d}$ whenever $n \ge t + \Delta$, giving off-diagonal row-sum norm $\le \tilde{\varepsilon}(\Delta - 1)$ and contraction $\le \frac{\gamma(\theta_V) + \tilde{\varepsilon}(\Delta - 1)}{1 - \tilde{\varepsilon}(\Delta)}$; picking $\Delta = \lceil\log_2\frac{4}{1-\gamma(\theta_V)}\rceil + 3 = O(\log(1/\theta_V))$ makes this strictly $< 1$ (independent of $t$ and $n$), yielding $r = O_V(t^2 + \log(1/\epsilon))$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:depth-transition}]
\textbf{(1) Depth-$1$ impossibility ($t \ge 6$) against arbitrary global diagonals, and sharpness ($t \in \{4,5\}$):} By partial trace, assume $t = 6$. Let $C := \{000000, 111100, 001111, 110011\} \subset \F_2^6$, $|u_1\rangle := \frac{1}{2}\sum_{c\in C}|c\rangle \in (\C^2)^{\otimes 6}$, and let $U_A \in \U(2^6)$ be the involution $U_A|y\rangle := |y \oplus (|y|\bmod 2)1^6\rangle = 2^3 r(T_6^{\mathrm{anti}})$, which commutes with $\Cl_1^{\otimes 6}$ and fixes $|u_1\rangle$. For any $C_0 \in \Cl_n$, $C_0^{\otimes 6}|u_1\rangle^{\otimes n}$ is stabilized by $Z_{q,1}Z_{q,2}Z_{q,3}Z_{q,4}$ and $Z_{q,3}Z_{q,4}Z_{q,5}Z_{q,6}$ on every qubit $q \in [n]$, forcing every qubit's $6$-bit column into $C^\perp$. On $C^\perp \subset \F_2^6$, direct check shows $U_A|y\rangle = W_\sigma|y\rangle$ identically for $\sigma := (1\,2)(3\,4)(5\,6) \in S_6$ (every $y \in C^\perp$ has $y_1\oplus y_2 = y_3\oplus y_4 = y_5\oplus y_6 = |y|\bmod 2$). Since $D^{\otimes 6}$ preserves $(C^\perp)^n$ and commutes with $W_\sigma^{\otimes n}$ for \emph{any} global $n$-qubit diagonal unitary $D \in \U(2^n)$, $U_A^{\otimes n}$ commutes with $D^{\otimes 6}$ on $\supp(C_0^{\otimes 6}|u_1\rangle^{\otimes n})$ and with $C_1^{\otimes 6}$, giving $\Tr(U_A^{\otimes n}\Phi_\nu^{(6)}(|u_1\rangle\langle u_1|^{\otimes n})) = 1$. On the Haar side, for $n \ge 7$ (absorbing $n \le 6$ into $O(2^{-n})$), Lemma~\ref{lem:gram} gives $\|G_{SS}^{-1}\|_{\op} \le 2$, $|a_\pi| = 2^{-3}|T_6^{\mathrm{anti}}\cap T_\pi| \le 4$, and $|b_\sigma| = 2^{-3}|\langle u_1|W_\sigma|u_1\rangle| \le 1/8$, whence $|\Tr(U_A^{\otimes n}\Phi_{\mathrm{Haar}}^{(6)}(|u_1\rangle\langle u_1|^{\otimes n}))| \le 1440\cdot 2^{-n}$ and $\|\Phi_\nu^{(6)} - \Phi_{\mathrm{Haar}}^{(6)}\|_\diamond \ge 1 - O(2^{-n})$. For sharpness at $t \in \{4,5\}$, total isotropy gives $\mathrm{proj}_1(T) \subseteq K_1(T)^\perp \implies \kappa_1(T) = \kappa_2(T)$ (see Part~(3) below); any $T \in \bar{S}$ cannot have $\kappa(T) = 0$ (any non-unit column of $A \in \mathrm{GL}(t,\F_2)$ preserving weight $\bmod 4$ has weight $\ge 5$, impossible for $t=4$ and forcing $(0, 1^5\oplus e_j)\in T$ for $t=5$) and has $\kappa_1(T) \le 1$ (two distinct weight-$4$ vectors in $\F_2^5$ have XOR of weight $2$), forcing $\kappa_1(T) = 1$ ($\kappa(T) = 2$) on all of $\bar{S}$. In the Schur factorization of Part~(3) below, $\kappa_1 \equiv 1$ on $\bar{S}$ implies $R_\infty = 0$ identically, giving $\|\Phi_{\nu_{1,n}}^{(t)} - \Phi_{\mathrm{Haar}}^{(t)}\|_\diamond = O((3/4)^n)$.

\medskip\noindent\textbf{(2) Depth-$2$ impossibility for all $t \ge 16$:} By partial trace, assume $t = 16$. Let $H_8 \subset \F_2^8$ be the $[8,4,4]$ self-dual doubly-even extended Hamming code (weights $\{0,4,8\}$), $C_2 := H_8 \oplus H_8 \subset \F_2^{16}$, $|u_2\rangle := 2^{-4}\sum_{c\in C_2}|c\rangle$, and $a := 1^8 0^8, b := 0^8 1^8 \in C_2$. Since $C_2 = C_2^\perp$ is doubly-even, $|\phi\rangle := C_0^{\otimes 16}|u_2\rangle^{\otimes n}$ is stabilized by $Z_q^c$ ($c \in C_2$, forcing every qubit's column $y_q = (y_q^{(1)}, y_q^{(2)})$ into $H_8\oplus H_8$) and by $P_q^a, P_q^b$ for all $P \in \{I,X,Y,Z\}$. On $(H_8\oplus H_8)^n$, flipping $y_q^{(1)} \mapsto y_q^{(1)} \oplus 1^8$ changes $|y_q^{(1)}|$ by $\pm 8$ or $0$, $|y_q^{(1)}\wedge y_{q'}^{(1)}|$ by $0 \pmod 4$, and $|y_q^{(1)}\wedge y_{q'}^{(1)}\wedge y_{q''}^{(1)}|$ by $|y_{q'}^{(1)}\wedge y_{q''}^{(1)}| \equiv 0 \pmod 2$ (since $H_8$ is doubly-even and self-dual, so every codeword has weight divisible by $4$ and every pair of codewords has even intersection), so $D_1^{\otimes 16}$ commutes with $X_q^a, X_q^b, Z_q^a, Z_q^b, Y_q^a, Y_q^b$ on $\supp(|\phi\rangle)$ for any tensor product $D_1$ of $T$-powers, $CS$, and $CCZ$ gates. Thus $C_1^{\otimes 16}(D_1 C_0)^{\otimes 16}|u_2\rangle^{\otimes n}$ is stabilized by $Z_q^a, Z_q^b$, forcing $a\cdot y_q = b\cdot y_q = 0$ on every qubit. The involution $f(y) := y \oplus (a\cdot y)b \oplus (b\cdot y)a$ defines $T_0 := \{(f(y), y)\} \in \Sigma_{16,16}\setminus S_{16}$ and $U_{T_0} := 2^8 r(T_0) \in \U(2^{16})$ commuting with $\Cl_n^{\otimes 16}$ and acting as the exact identity on $\{y : a\cdot y = b\cdot y = 0\}$, hence commuting with $D_2^{\otimes 16}$ for any global diagonal $D_2 \in \U(2^n)$ and yielding $\Tr(U_{T_0}^{\otimes n}\Phi_\nu^{(16)}(|u_2\rangle\langle u_2|^{\otimes n})) = 1$. On the Haar side ($n \ge 17$), $|a_\pi| \le 2^7$ and $|b_\sigma| \le 2^{-8}$ give $|\Tr(U_{T_0}^{\otimes n}\Phi_{\mathrm{Haar}}^{(16)}(|u_2\rangle\langle u_2|^{\otimes n}))| \le 16!\cdot 2\cdot 2^{-n} = O(2^{-n})$, proving $\|\Phi_\nu^{(16)} - \Phi_{\mathrm{Haar}}^{(16)}\|_\diamond \ge 1 - O(2^{-n})$.

\medskip\noindent\textbf{(3) Poset M\"obius inversion, $R_\infty^3 = 0$ (all $t$), $R_\infty^2 = 0$ ($t \le 15$), and depth-$2$ for $R_m, C^{m-1}Z$ ($m \ge 4$):}
For every $T \in \Sigma_{t,t}$, total isotropy gives $\mathrm{proj}_1(T) \subseteq K_1(T)^\perp \implies t - \kappa_2(T) \le t - \kappa_1(T)$ and symmetrically, so $\kappa_1(T) = \kappa_2(T)$, $\mathrm{proj}_1(T) = K_1(T)^\perp$, and $\kappa(T) = 2\kappa_1(T)$ is even. Thus $D_{T,T} = 2^{n\kappa_1(T)}$ and $(D^{-1} G D)_{T,T'} = 2^{n(\kappa_1(T') - \kappa_1(T) - d(T,T'))} \le 1$. Define the partial order $T \preceq T' \iff \kappa_1(T') - \kappa_1(T) = d(T,T')$, which holds iff $K_1(T) \subseteq K_1(T')$ and $T' = (T\cap T') + (K_1(T')\times\{0\})$ (and symmetrically $K_2(T)\subseteq K_2(T')$, $T' = (T\cap T') + (\{0\}\times K_2(T'))$, whence $K_1(T)\times\{0\} \subseteq T\cap T'$ and $\mathrm{proj}_1(T\cap T') = K_1(T')^\perp$). Every interval $[T, T']$ in $(\Sigma_{t,t},\preceq)$ is isomorphic to the subspace lattice $\mathcal{L}(K_1(T')/K_1(T)) \cong \mathcal{L}(\F_2^{d(T,T')})$ via $U_1 \mapsto (T\cap (U_1\times\{0\})^\perp) + (U_1\times\{0\})$, so $(G_\infty)_{T,T'} := \mathbf{1}[T \preceq T']$ has exact M\"obius inverse $(G_\infty^{-1})_{T,T'} = \mathbf{1}[T \preceq T'](-1)^{d(T,T')} 2^{\binom{d(T,T')}{2}}$ with $\|G_\infty^{-1}\|_{\infty\to\infty} \le 10\cdot 2^{\frac{5}{8}t^2}$.

At $k = n$, $D_S = I_S$ and $T \not\preceq T_\pi$ for $T \in \bar{S}, \pi \in S$, so $D_{\bar{S}}^{-1} \Sigma D_{\bar{S}} = G_{\infty,\bar{S}\bar{S}} + O(|\Sigma_{t,t}|^2 2^{-n})$. For $T_{\mathrm{gate}}^{\otimes n}$, $(D^{-1} M D)_{T,T'} = 2^{n(\kappa_1(T')-\kappa_1(T)-d(T,T'))}(\E_{T\cap T'}[(-1)^q])^n$ equals $1$ if $T \preceq T'$ and $q|_{T\cap T'} \equiv 0$, and has magnitude $\le (3/4)^n$ otherwise (if $q|_W \not\equiv 0$ on $W := T\cap T'$, then $q(0)=0$ implies both $q$ and $1\oplus q$ are nonzero in $\RM(3, \dim W)$, giving $|\E_W[(-1)^q]| \le 3/4$; note $\dim W = 1 \implies W = \langle 1^{2t}\rangle \implies q \equiv 0$, and $\dim W = 2 \implies \Pr[q=1] \in \{0, 1/2\}$ since $q(u\oplus 1^{2t}) = q(u)$). Defining $(M_{\infty,\bar{S}\bar{S}})_{T,T'} := \mathbf{1}[T \preceq T' \text{ and } q|_{T\cap T'} \equiv 0]$ and $R_\infty := G_{\infty,\bar{S}\bar{S}}^{-1} M_{\infty,\bar{S}\bar{S}}$, we have $D_{\bar{S}}^{-1} R D_{\bar{S}} = R_\infty + E_n$ with $\|E_n\|_{\infty\to\infty} \le 2^{O(t^2)}(3/4)^n$ for $n \ge C t^2$ (and identically for $CS^{\otimes\lfloor n/2\rfloor}$ with $p_T|_{W\times W}\equiv 0$ and rate $(9/16)^{\lfloor n/2\rfloor}$, since on any subspace $W = T\cap T'$ with $p_T|_{W\times W}\not\equiv 0$, either $\omega|_W \equiv 0$—making $p_T$ nonzero alternating bilinear with $|\E_{W\times W}[(-1)^{p_T}]| \le 1/4$—or $\omega|_W\not\equiv 0$—giving $|\E_{W\times W}[(-1)^{p_T}]| \le \frac{1}{8} + \frac{7}{8}\cdot\frac{1}{2} = \frac{9}{16}$ by the unsigned quadratic Gauss sum—and for $CCZ^{\otimes\lfloor n/3\rfloor}$ with $\omega|_{W^3}\equiv 0$ and rate $(11/32)^{\lfloor n/3\rfloor}$).

\emph{Proof of $R_\infty^3 = 0$ (all $t \ge 1$):} Factoring $R_\infty^3 = G_{\infty,\bar{S}\bar{S}}^{-1}(M_\infty G_\infty^{-1} M_\infty G_\infty^{-1} M_\infty)$, it suffices to show $M_\infty G_\infty^{-1} M_\infty G_\infty^{-1} M_\infty = 0$ on $\bar{S}$. Otherwise there is a chain $T_0 \xrightarrow{M_\infty} T_1 \xrightarrow{G_\infty^{-1}} T_1' \xrightarrow{M_\infty} T_2 \xrightarrow{G_\infty^{-1}} T_2' \xrightarrow{M_\infty} T_3$ in $\bar{S}$. By Theorem~\ref{thm:rm3} (or Lemma~\ref{lem:subalg} for $CS, CCZ$), $T_0 \prec T_1$ is strict, so $\kappa_1(T_1) > \kappa_1(T_0) \ge 0$ and there is a nonzero $c_1 \in K_1(T_1) \subseteq K_1(T_1')$. From $T_1' \xrightarrow{M_\infty} T_2$, $(c_1,0) \in T_1'\cap T_2$ and $\mathrm{proj}_1(T_1'\cap T_2) = K_1(T_2)^\perp$, with $8 \mid (|x|-|y|)$ (or $\omega \equiv 0$ for $CS, CCZ$) on $T_1'\cap T_2$. Setting $S_1 := \supp(c_1)$ and $B := \{u|_{S_1} : u \in K_1(T_2),\, \supp(u)\subseteq S_1\} \subseteq \F_2^{S_1}$, code duality gives $B^\perp = (K_1(T_2)^\perp)|_{S_1}$. For $T_{\mathrm{gate}}$, $8 \mid (|c_1| - 2|x\wedge c_1|) \implies 4 \mid |x|_{S_1}|$ makes $B^\perp$ doubly-even ($B^\perp \subseteq B$), while $T_2 \preceq T_2' \xrightarrow{M_\infty} T_3$ puts $K_1(T_2)\times\{0\} \subseteq T_2'\cap T_3$, making $B$ triply-even ($B \subseteq B^\perp$); thus $B = B^\perp$ is a self-dual triply-even code of length $|S_1| \ge 8$, so $T_B := B \times B \in \Sigma_{|S_1|,|S_1|}\setminus S_{|S_1|}$ has $q_{T_B} \equiv 0$, contradicting Theorem~\ref{thm:rm3}! (For $CS$ and $CCZ$, $\omega|_{T_1'\cap T_2}\equiv 0$ gives $|x_1\wedge x_2\wedge c_1| \equiv 0 \pmod 2$ on $K_1(T_2)^\perp$, making $B^\perp$ self-orthogonal ($B^\perp \subseteq B$), while $B \subseteq K_1(T_2)|_{S_1}$ is doubly-even ($B \subseteq B^\perp$), so $B = B^\perp$ is a self-dual doubly-even code; then $T_2' \xrightarrow{M_\infty} T_3$ gives $\omega|_{B\times\{0\}} \equiv 0$, forcing $B$ to be closed under $\wedge$ and hence a Boolean subalgebra of even-weight atoms of size $\ge 4$, impossible since $B = B^\perp$ has $\dim B = |S_1|/2$!) Hence $R_\infty^3 = 0$, yielding $\|\Phi_{\nu_{3,n}}^{(t)} - \Phi_{\mathrm{Haar}}^{(t)}\|_\diamond \le 2^{O(t^2)}(3/4)^n$.

\emph{Proof of $R_\infty^2 = 0$ for all $t \le 15$ ($T, CS, CCZ$):} Factoring $R_\infty^2 = G_{\infty,\bar{S}\bar{S}}^{-1}(M_\infty G_\infty^{-1} M_\infty)$, suppose $T_0 \prec T_1 \preceq T_1' \prec T_2$ is a nonzero chain in $\bar{S}$ at $t \le 15$. For every nonzero $c \in K_1(T_1')$, the self-dual doubly-even code $B_c = B_c^\perp$ on $S_c := \supp(c)$ constructed above has $8 \mid |S_c|$ (its stabilizer state $|\psi_{B_c}\rangle$ is fixed by $H^{\otimes |S_c|}$ and $S^{\otimes |S_c|}$, hence by $((SH)^3)^{\otimes |S_c|} = e^{i\pi|S_c|/4} I$). If $\dim K_1(T_1') \ge 2$, pick distinct nonzero $c_1, c_2 \in K_1(T_1')$ with zero-padded codes $\widetilde{B}_1, \widetilde{B}_2 \subseteq K_1(T_2)$ and $k := |S_1\cap S_2|$; since $\widetilde{B}_1 + \widetilde{B}_2 \subseteq K_1(T_2)$ is self-orthogonal on $S_1\cup S_2$, $\dim(\widetilde{B}_1\cap\widetilde{B}_2) \ge k/2$, so $\widetilde{B}_1\cap\widetilde{B}_2$ is a self-dual doubly-even code of length $k$, forcing $8 \mid k$; as $|S_1|, |S_2|, |S_1\triangle S_2| \ge 8$, we get $|S_1\cup S_2| \ge 16$, contradicting $t \le 15$. Thus $\dim K_1(T_1') = 1$, forcing $\kappa_1(T_0) = 0$ and $K_1(T_1) = K_1(T_1') = \{0, c_1\}$ with $|c_1| = 8$. Hence $T_0 = \{(Ay, y)\}$ for $A \in O_t(\F_2)\setminus S_t$ ($A^T A = A A^T = I_t$, $A 1^t = 1^t$, $|Ay|\equiv|y|\pmod 4$). Setting $d := A^T c_1$ ($|d| \ge 4$ even), $T_0\cap T_1 = \{(Ay, y) : y \in d^\perp\}$, and $\omega|_{T_0\cap T_1}\equiv 0$ gives $(Ay_1\wedge Ay_2, y_1\wedge y_2) \in (T_0\cap T_1)^\perp = T_0 + \langle(c_1,0)\rangle$, hence $Ay_1\wedge Ay_2 \oplus A(y_1\wedge y_2) \in \{0, c_1\}$ for all $y_1, y_2 \in d^\perp$. Every row $r_k$ of $A$ with $k \notin \supp(c_1)$ therefore satisfies $r_k\cdot(y_1\wedge y_2) = (r_k\cdot y_1)(r_k\cdot y_2)$ for all $y_1, y_2 \in d^\perp$, which forces $|r_k| = 1$: indeed, $r_k\cdot d = (Ad)_k = (c_1)_k = 0$ makes $|R\cap D|$ even ($R := \supp(r_k)$, $D := \supp(d)$); if $|R\cap D|=0$ and $|R|\ge 2$, taking $y_1 = e_i, y_2 = e_j \in d^\perp$ ($i,j\in R$) gives a contradiction, while if $|R\cap D|\ge 2$, picking distinct $j_1,j_2 \in R\cap D$ and $j_3,j_4 \in D\setminus\{j_1,j_2\}$ (since $|D|\ge 4$) yields a contradiction via $y_1 = e_{j_1}\oplus e_{j_2}, y_2 = e_{j_1}\oplus e_j$ if some $j\in\{j_3,j_4\}$ lies in $R$, or via $y_1 = e_{j_1}\oplus e_{j_3}, y_2 = e_{j_2}\oplus e_{j_4}$ otherwise. By $AA^T = I_t$, $A$ splits up to permutation as $A_8 \oplus I_{t-8}$ with $A_8 \in O_8(\F_2)\setminus S_8$, $\supp(c_1) = [8]$, and $d = A^T c_1 = (1^8, 0^{t-8})$, so $A_8 y_1\wedge A_8 y_2 \oplus A_8(y_1\wedge y_2) \in \{0, 1^8\}$ for all even-weight $y_1, y_2 \in \F_2^8$. Partitioning $[8]$ into four disjoint pairs $y_r = e_{i_r}\oplus e_{j_r}$, each $A_8 y_r$ has weight $\equiv 2\pmod 4$ (hence $< 8$), so $y_r\wedge y_s = 0 \implies A_8 y_r\wedge A_8 y_s = 0$ (pairwise disjoint) summing to $1^8$, forcing $|a_i\oplus a_j| = 2$ for all columns $a_i := A_8 e_i$ ($i\neq j$). Since $|a_i| \in \{1,5\}$ (and $|5-1| = 4 > 2$ forbids mixing weights $1$ and $5$) and $A_8 \notin S_8$, all $|a_i| = 5$; then $b_i := a_i \oplus a_1$ ($i=2,\dots,8$) are $7$ pairwise-intersecting weight-$2$ vectors on $[8]$, hence a star $b_i = e_r\oplus e_{s_i}$, so $\{a_1,\dots,a_8\} = \{v\oplus e_k : k\in[8]\}$ ($v := a_1\oplus e_r$), whose weights cannot all equal $5$, a contradiction!

\emph{Depth-$2$ universality for $R_m, C^{m-1}Z$ ($m \ge 4$):} Factoring $R_\infty^2 = G_\infty^{-1}(M_\infty G_\infty^{-1} M_\infty)$, for $R_m$ ($m \ge 4$) a single step $T_1' \xrightarrow{M_\infty} T_2$ has $16 \mid (|x|-|y|)$, forcing $B^\perp = (K_1(T_2)^\perp)|_{S_1}$ to be triply-even while $B$ is doubly-even, yielding a self-dual triply-even code $B = B^\perp$ in two steps (and on any $W = T\cap T'$ where $2^m \nmid (|x|-|y|)$, the smallest $j \le m-3$ with $2^{j+3}\nmid (|x|-|y|)$ puts $q_j \in \RM(j+3, \dim W)$ with $\Pr[q_j=1] \in [2^{-(j+3)}, 1-2^{-(j+3)}]$, trivially true even if $\dim W < j+3$, giving $c_m < 1$). For $C^{m-1}Z$ ($m \ge 4$), on any $W = T\cap T'$ with $f_m|_{W^m} \not\equiv 0$, $f_m \in \RM(m, m\dim W)$ with $f_m(0)=0$ gives $t$-independent contraction $\le 1 - 2^{1-m} < 1$; and on $T_1'\xrightarrow{M_\infty} T_2$, plugging $u_m = (c_1, 0)$ into $f_m|_{T_1'\cap T_2}\equiv 0$ gives $|x_1\wedge\dots\wedge x_{m-1}\wedge c_1| \equiv 0 \pmod 2$ on $K_1(T_2)^\perp$, and since $1^{S_1} = c_1|_{S_1} \in B^\perp$ ($c_1 \in K_1(T_2) \subseteq K_1(T_2)^\perp$), repeating $1^{S_1}$ yields vanishing pairwise ($B^\perp \subseteq B \implies B = B^\perp$) and triple intersections on $B = B^\perp$, again a contradiction in two steps!
\end{proof}

\section{Spectral Gap, Relative-Error Designs, Perturbation Stability, and $\Omega(n + t)$ / Multi-Qubit Lower Bounds}\label{sec:gap}

\begin{proof}[Proof of Theorem~\ref{thm:gap}]
For $t \in \{1,2,3\}$, $\mathcal{W} = \{0\}$ and~\eqref{eq:lambda-k}--\eqref{eq:lambda-proj} are trivial; assume $t \ge 4$. Because $T_{\mathrm{gate}}^\dagger = T_{\mathrm{gate}} S^\dagger$ ($S^\dagger \in \Cl_1$), $\Pi_{\Cl_n}\mathcal{T}_{U_k}\Pi_{\Cl_n} - \Pi_{\U(2^n)}$ is Hermitian and supported on $\mathcal{W} = \Comm_t(\Cl_n) \cap \Comm_t(\U(2^n))^\perp$. For any nonzero $X = \sum_T \alpha_T r(T)^{\otimes n} \in \mathcal{W}$, splitting $\alpha = \alpha_S + \alpha_{\bar{S}}$ gives $(G\alpha)_S = 0 \implies \alpha_S = -((G-I)\alpha)_S$. Writing $M_{\mathrm{off}}$ for the off-diagonal part of $M$, since $G - I$ is symmetric and $|(M_{\mathrm{off}})_{T,T'}| \le (G - I)_{T,T'}$ (by diagonality of $U_k$), both the max row sum and max column sum of $G-I$ and $M_{\mathrm{off}}$ are $\le \varepsilon$, so Schur's test gives $\|G-I\|_{\op} \le \varepsilon$ and $\|M_{\mathrm{off}}\|_{\op} \le \varepsilon$. Hence $\|\alpha_S\|_2 \le \varepsilon\|\alpha\|_2$, $|\langle X, \mathcal{T}_{U_k}(X)\rangle| \le ((3/4)^k + \varepsilon + \varepsilon^2)\|\alpha\|_2^2$, and dividing by $\|X\|_2^2 \ge (1-\varepsilon)\|\alpha\|_2^2$ yields~\eqref{eq:lambda-k}. The identical argument applies to $k$-parallel $CS$ (base $7/16$), $CCZ$ ($11/32$), $C^{m-1}Z$ ($1 - \frac{63}{8}\cdot 2^{-m}$), $\overline{\mathcal{T}}_{R_m, k}$, and $\Pi_{\langle T_{\mathrm{gate}}\rangle}^{\otimes n}$ ($7/8$). For arbitrary non-diagonal $V \in \U(2)\setminus\Cl_1$ with $k \le n - t - 2$, symmetrized $\overline{\mathcal{T}}_{V,k}$ is Hermitian and satisfies $|(M_{\mathrm{off}})_{T,T'}| \le 2^{-(n-k)d(T,T')}$, so Schur's test yields $\|M_{\mathrm{off}}\|_{\op} \le \varepsilon(n-k, t)$ and the claimed bound. Finally, since $\langle T_{\mathrm{gate}}\rangle^{\otimes n} \subset \U(2)^{\otimes n} \subset \U(4)^{\otimes n/2}$ reverses commutant inclusions, Loewner monotonicity $0 \preceq \Pi_{\mathcal{W}}\Pi_{\U(4)}^{\otimes n/2}\Pi_{\mathcal{W}} \preceq \Pi_{\mathcal{W}}\Pi_{\U(2)}^{\otimes n}\Pi_{\mathcal{W}} \preceq \Pi_{\mathcal{W}}\Pi_{\langle T_{\mathrm{gate}}\rangle}^{\otimes n}\Pi_{\mathcal{W}}$ (with $n$ even for $\U(4)^{\otimes n/2}$) yields~\eqref{eq:lambda-proj}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:relative}, Theorem~\ref{thm:approx-cl}, and Corollary~\ref{cor:approx-diamond}]
Let $d = 2^n$. Every unitary channel $\mathcal{T}_U$ has Choi state supported inside $\supp(J(\Phi_{\mathrm{Haar}}^{(t)})) = \bigoplus_{\lambda \vdash t,\, \ell(\lambda) \le d} \mathcal{Q}_\lambda \otimes \mathcal{Q}_\lambda^* \otimes \C|\Phi_{\mathcal{P}_\lambda}\rangle$, whose minimum nonzero eigenvalue is $\mu_{\min} = \min_{\lambda}\frac{\dim\mathcal{P}_\lambda}{d^t \dim\mathcal{Q}_\lambda} \ge d^{-2t} = 2^{-2nt}$. Writing $\Psi := J(\Phi_\nu^{(t)}) - J(\Phi_{\mathrm{Haar}}^{(t)})$,
\[
  \|\Psi\|_{\op} \;\le\; \|\Psi\|_2 \;=\; d^{-t}\,\|\Phi_\nu^{(t)} - \Phi_{\mathrm{Haar}}^{(t)}\|_2 \;\le\; \|\Phi_\nu^{(t)} - \Phi_{\mathrm{Haar}}^{(t)}\|_{\op}
\]
holds without any rank assumption since $\dim\mathrm{End}((\C^d)^{\otimes t}) = d^{2t}$. Because $\supp(J(\Phi_\nu^{(t)})) \subseteq \supp(J(\Phi_{\mathrm{Haar}}^{(t)}))$, the inequality $\|\Psi\|_{\op} \le \epsilon\mu_{\min}$ implies $-\epsilon J(\Phi_{\mathrm{Haar}}^{(t)}) \preceq \Psi \preceq \epsilon J(\Phi_{\mathrm{Haar}}^{(t)})$, which by Choi's theorem is equivalent to $(1-\epsilon)\Phi_{\mathrm{Haar}}^{(t)} \preceq_{\mathrm{cp}} \Phi_\nu^{(t)} \preceq_{\mathrm{cp}} (1+\epsilon)\Phi_{\mathrm{Haar}}^{(t)}$ whenever $2^{2nt}\|\Phi_\nu^{(t)} - \Phi_{\mathrm{Haar}}^{(t)}\|_{\op} \le \epsilon$.

For Corollary~\ref{cor:relative}(1), let $\Delta := n - t \ge 6$ and $m := \min(k, \Delta)$. By Lemma~\ref{lem:gram}, $\varepsilon \le \tilde{\varepsilon}(6) < 0.00785$ and $\varepsilon \le 0.503\cdot 2^{-\Delta}$ for $\Delta \ge 6$, so $(3/4)^k \le 2^{-0.415 m}$ and $\varepsilon + \varepsilon^2 \le \min(0.008,\; 0.507\cdot 2^{-m})$, whence $\lambda_k \le \frac{2^{-0.415 m} + \min(0.008,\, 0.507\cdot 2^{-m})}{1 - 0.008} \le 2^{-0.24 m}$ (at $m = 1$: $\frac{0.75 + 0.008}{0.992} < 0.765 < 2^{-0.24}$; at $m = 2$: $\frac{2^{-0.83} + 0.507/4}{0.992} < 0.695 < 2^{-0.48}$, and monotonically tighter for $m \ge 3$). Plugging into $2^{2nt}\lambda_k^r \le \epsilon$ yields $r = O(\frac{nt + \log(1/\epsilon)}{k})$ for all $1 \le k \le n - t$ (and at $k = 1, t \le n-3$, $\lambda_1 < 0.874$ directly gives $O(nt + \log(1/\epsilon))$). For Corollary~\ref{cor:relative}(2), at $t \le (1-\delta)n$ and $n \ge 14/\delta$, Theorem~\ref{thm:gap} gives $\lambda_n \le \bar{\lambda}_n := 2^{-0.2\delta n}$ (and for arbitrary $V \in \U(2)\setminus\Cl_1$ at $k = \lfloor \frac{\delta}{2}n\rfloor$, $\varepsilon(n-k, t) \le 2^{-\frac{\delta}{2}n}$ and diagonal $\le \gamma(\theta_V)^{\lfloor\frac{\delta}{2}n\rfloor}$), yielding linear depth $O_{\delta,V}(t + \frac{\log(1/\epsilon)}{n})$. To upgrade to \emph{strong} adaptive $(U, U^\dagger, U^*, U^T)$ $t$-query indistinguishability, fix any $t_1 + t_2 = t$ and consider $\widetilde{\Phi}_\nu^{(t_1,t_2)}(X) := \E_{U\sim\nu}[(U^{\otimes t_1}\otimes (U^*)^{\otimes t_2}) X ((U^\dagger)^{\otimes t_1}\otimes (U^T)^{\otimes t_2})]$. Because $|U^\dagger\rangle\!\rangle = \mathrm{SWAP}|U^*\rangle\!\rangle$ (a fixed unitary preserving CP order), relative-error security for $(t_1, t_2)$ queries to $(U, U^\dagger)$ (and analogously $U^*, U^T$) is equivalent to relative-error approximation of $\widetilde{\Phi}_\nu^{(t_1,t_2)}$. Since partial transpose $\mathrm{PT}_2$ on the $t_2$ registers is a Hilbert--Schmidt isometry satisfying $(U^* M U^T)^T = U M^T U^\dagger$, we have $\mathrm{PT}_2 \circ \widetilde{\mathcal{T}}_U^{(t_1,t_2)} \circ \mathrm{PT}_2^{-1} = \mathcal{T}_U^{(t)}$ identically, whence $\|\widetilde{\Phi}_\nu^{(t_1,t_2)} - \widetilde{\Phi}_{\mathrm{Haar}}^{(t_1,t_2)}\|_{\op} = \|\Phi_\nu^{(t)} - \Phi_{\mathrm{Haar}}^{(t)}\|_{\op}$. By mixed Schur--Weyl duality, $J(\widetilde{\Phi}_\nu^{(t_1,t_2)})$ is supported inside $\supp(J(\widetilde{\Phi}_{\mathrm{Haar}}^{(t_1,t_2)}))$ with minimum nonzero eigenvalue $\mu_{\min} \ge d^{-2t} = 2^{-2nt}$, so the identical bound $2^{2nt}\lambda_n^r \le \epsilon$ yields strong adaptive $t$-query indistinguishability~\cite{Schuster2025}. Finally, Corollary~\ref{cor:relative}(3) follows directly from the two-layer brickwork gluing lemma of~\cite{Schuster2025} on patches of size $m = 2\xi = \Theta(t + \log(nt/\epsilon))$ and patch accuracy $\epsilon' = \Theta(\epsilon/n)$, where Item~2 ($\delta = 1/2$) gives $T$-depth $O(t + \frac{\log(n/\epsilon)}{m}) = O(t)$ per layer and 1D Clifford depth $O(m)$ per round, hence total 1D depth $O(t(t + \log(nt/\epsilon)))$.

For Theorem~\ref{thm:approx-cl}, writing $\mathcal{E} := \Phi_{\mu_{\Cl}}^{(t)} = \Pi_{\Cl_n} + E$ ($\|E\|_{\op} \le \eta$) and $A := \mathcal{E}\mathcal{T}_{U_k}\mathcal{E} - \Pi_{\U(2^n)}$, we have $A\Pi_{\U(2^n)} = \Pi_{\U(2^n)}A = 0$, so $(\mathcal{E}\mathcal{T}_{U_k}\mathcal{E})^r - \Pi_{\U(2^n)} = A^r$ with $\|A\|_{\op} \le \lambda_k + 2\eta + \eta^2$, proving~\eqref{eq:approx-cl}. For Item~1, at $k=1, t \le n-4, \eta \le 0.04$, $\lambda_1 < 0.809$ gives $\|A\|_{\op} < 0.891$; sandwiching $(\mathcal{E}\mathcal{T}_{U_1}\mathcal{E})^r$ between two boundary layers $\mathcal{E}_{\mathrm{end}} = \Pi_{\Cl_n} + E_{\mathrm{end}}$ supported on $\Cl_n$ ($\|E_{\mathrm{end}}\|_{\op} \le \eta_{\mathrm{end}} \le 2^{-nt/2}\sqrt{\epsilon}$) gives
\[
  \bigl(F_\nu^{(t)} - F_{\mathrm{Haar}}^{(t)}\bigr)^{1/2}
  \;=\; \|\mathcal{E}_{\mathrm{end}} A^r \mathcal{E}_{\mathrm{end}}\|_2
  \;\le\; (1 + 2\eta_{\mathrm{end}})\,|\Sigma_{t,t}|^{1/2}\|A^r\|_{\op} + 2^{nt}\eta_{\mathrm{end}}^2\|A^r\|_{\op}
  \;\le\; 2\epsilon
\]
for $r = O(t^2 + \log(1/\epsilon))$, yielding $F_\nu^{(t)} - F_{\mathrm{Haar}}^{(t)} \le 4\epsilon^2$. Item~2 follows from the Choi bound above since $\eta \le \frac{1}{4}\bar{\lambda}_n \implies \lambda_n + 2\eta + \eta^2 \le 2\bar{\lambda}_n$. Finally, Corollary~\ref{cor:approx-diamond} follows immediately by CPTP contractivity and telescoping of the diamond norm across the $r+1$ Clifford layers.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:lower}]
For Items~1--3, by partial trace over copies $5,\dots,t$, $\E_{U\sim\nu}[(U|0^n\rangle\langle 0^n|U^\dagger)^{\otimes 4}] \preceq (1+\epsilon)\E_{\psi\sim\mathrm{Haar}}[|\psi\rangle\langle\psi|^{\otimes 4}]$. Consider the positive semidefinite observable (directly linked to the stabilizer $2$-R\'enyi entropy~\cite{Leone2022})
\[
  \Xi_4 \;:=\; 2^{-n}\sum_{P \in \mathcal{P}_n} P^{\otimes 4}
  \;=\; 2^n \left(\frac{I^{\otimes 4}+X^{\otimes 4}+Y^{\otimes 4}+Z^{\otimes 4}}{4}\right)^{\!\otimes n} \;\succeq\; 0.
\]
For $d = 2^n$ and every $P \neq I$, $\Tr(P^{\otimes 4}\Pi_{\mathrm{sym}}^4) = \frac{3d^2 + 6d}{24}$ gives $\E_{\psi\sim\mathrm{Haar}}[\langle\psi|P|\psi\rangle^4] = \frac{3}{(d+1)(d+3)}$, so $\E_{\psi\sim\mathrm{Haar}}[\Tr(\Xi_4 |\psi\rangle\langle\psi|^{\otimes 4})] = \frac{1}{d}(1 + \frac{3(d^2-1)}{(d+1)(d+3)}) = \frac{4}{2^n + 3}$, while $\Tr(\Xi_4 |\psi\rangle\langle\psi|^{\otimes 4}) = 2^{-n}\sum_{P\in\mathcal{P}_n} \langle\psi|P|\psi\rangle^4$ is Clifford-invariant and equals $1$ on $|0^n\rangle$.
\begin{enumerate}
  \item \emph{(Single-qubit gates):} Any $V \in \U(2)$ acts orthogonally on the $3$ non-identity Paulis on its qubit, so Cauchy--Schwarz gives $\sum_{P\neq I}(v'_P)^4 \ge \frac{1}{3}\sum_{P\neq I}v_P^4$ (and $\ge \frac{1}{2}$ for diagonal $R_\theta$, which fixes $Z$), yielding $\Tr(\Xi_4|\psi_U\rangle\langle\psi_U|^{\otimes 4}) \ge 3^{-K}$ (resp.\ $2^{-K}$). For $T$-gates (and $T^\dagger = T S^\dagger$), the stabilizer-extent decomposition $T_{\mathrm{gate}} = \alpha I + \beta S$ ($|\alpha|=|\beta| = \frac{1}{2\cos(\pi/8)}$)~\cite{BravyiGosset2016,Bravyi2019} gives $F_{\Stab}(|\psi_U\rangle) \ge \cos(\pi/8)^{2K}$, and Jensen's inequality on the maximizing stabilizer group $G_S$ yields $\Tr(\Xi_4|\psi_U\rangle\langle\psi_U|^{\otimes 4}) \ge F_{\Stab}(|\psi_U\rangle)^4 \ge \cos(\pi/8)^{8K}$. (For $t \gg n$, partial-tracing to $t' := \min(t, n^2)$ and evaluating $O_{t'} := \sum_{|S\rangle\in\Stab_n}|S\rangle\langle S|^{\otimes t'}$ gives $\cos(\pi/8)^{2Kt'} \le (1+\epsilon)|\Stab_n|/\binom{2^n+t'-1}{t'} \le (1+\epsilon)2.4\cdot 2^{(n^2+3n)/2} t'!/2^{nt'}$, sharpening the constant to $4.377\,n - o(n)$ for all $t \gg n$.)
  \item \emph{(Arbitrary and diagonal $m$-qubit gates):} Any $V \in \U(2^m)$ acts orthogonally on the $4^m - 1$ non-identity $m$-qubit Paulis ($\implies (4^m - 1)^{-1}$ per gate); any diagonal $m$-qubit gate preserves the $X$-component $a \in \F_2^m$ of the Hermitian Pauli basis $\{i^{a\cdot b} X^a Z^b : b \in \F_2^m\}$ and acts as a real orthogonal matrix $O^{(a)} \in O(2^m)$ on it ($\implies 2^{-m}$ per gate).
  \item \emph{($CCZ$/Toffoli and all $C^{m-1}Z$):} For $C^{m-1}Z = I - 2|1^m\rangle\langle 1^m|$ and each $a \neq 0$, $O^{(a)}$ splits into two disjoint $N \times N$ Householder reflections $H_N = I - 2|u\rangle\langle u|$ ($N = 2^{m-1}$, $u_b = \pm N^{-1/2}$) on $\{b\cdot a = 0\}$ and $\{b\cdot a = 1\}$. At $m = 3$ ($N = 4$, $CCZ$/Toffoli), Cauchy--Schwarz on each $4$-element block gives factor $1/4$ per gate, hence $K \ge \frac{1}{2}(n - 2 - \log_2(1+\epsilon))$. For arbitrary $m \ge 3$ (independent of $m$), normalizing a vector $x \in \mathbb{R}^N$ to mean $\frac{1}{N}\sum_{i=1}^N x_i = 1$ (if the mean is $0$, $H_N x = x$), the exact sum-of-squares identity
  \[
    (3+2\sqrt{2})\,x^4 - (x-2)^4 - (32+16\sqrt{2})(x-1)
    \;=\; (2+2\sqrt{2})\bigl(x^2 + 2(\sqrt{2}-1)x - 2\sqrt{2}\bigr)^2 \;\ge\; 0
  \]
  summed over $i = 1,\dots,N$ yields $\|H_N x\|_4^4 \le (3+2\sqrt{2})\|x\|_4^4$. Since $H_N^2 = I$, $\|H_N v\|_4^4 \ge (3+2\sqrt{2})^{-1}\|v\|_4^4$ for all $v \in \mathbb{R}^N$, giving $\Tr(\Xi_4|\psi_U\rangle\langle\psi_U|^{\otimes 4}) \ge (3+2\sqrt{2})^{-K}$ and $K \ge \frac{n - 2 - \log_2(1+\epsilon)}{\log_2(3+2\sqrt{2})} > 0.3932\,n - O_\epsilon(1)$.
  \item \emph{($\Omega(t)$ lower bound for $2n \le t \le 2^n$):} For any $\epsilon > 0$ relative-error unitary $t$-design $\nu$, $0 \preceq J(\Phi_\nu^{(t)}) \preceq (1+\epsilon)J(\Phi_{\mathrm{Haar}}^{(t)})$ implies $|\supp(\nu)|^{-1} \le \Tr(J(\Phi_\nu^{(t)})^2) \le (1+\epsilon)^2 \Tr(J(\Phi_{\mathrm{Haar}}^{(t)})^2) \le (1+\epsilon)^2 t!/2^{2nt}$. Pushing all Cliffords to the right writes any circuit with $\le K$ $T$-gates as $(\prod_{j=1}^K e^{i\frac{\pi}{8}P_j}) C_{\mathrm{tot}}$, yielding at most $|\Cl_n/\U(1)|(2\cdot 4^n)^K < 2^{2n^2 + 3n + (2n+1)K}$ distinct elements in $\PU(2^n)$, whence $K \ge \frac{2nt - 2n^2 - t\log_2 t - 3n - 2\log_2(1+\epsilon)}{2n+1} = \Omega(t)$ for $2n \le t \le 2^n$. For continuous single-qubit gates $V_1,\dots,V_K \in \U(2)$ ($\epsilon < 1$), each Clifford-conjugated $V_j^{\otimes t}$ has $\le 16^n$ Pauli-triple choices and spans dimension $\le \binom{t+3}{3}$, so $\mathrm{rank}(J(\Phi_\nu^{(t)})) \le 2^{2n^2+3n}(16^n\binom{t+3}{3})^K$, whereas $\mathrm{rank}(J(\Phi_{\mathrm{Haar}}^{(t)})) = \sum_\lambda (\dim\mathcal{Q}_\lambda)^2 \ge 2^{2nt}/t!$ by Cauchy--Schwarz, again forcing $K = \Omega(t)$ for $2n \le t \le 2^n$. \qedhere
\end{enumerate}
\end{proof}

\begin{remark}[State $t$-Designs, Three-Way Separation at $r = 1$, and the $o(t^2)$ Barrier]\label{rem:state-designs}
For additive trace-norm \emph{state} $t$-designs, applying Theorem~\ref{thm:gap} with symmetric-subspace Cauchy--Schwarz on $\vee^t(\C^{2^n})$ and the GNW stabilizer frame potential $F_{\Stab_n}^{(t)} \le \frac{|\Sigma_{t,t}|}{t!\,D_{\mathrm{sym}}}$~\cite{GNW2021} gives $\|\Phi_{\nu_{r,k}}^{(t)}(|0^n\rangle\langle 0^n|^{\otimes t}) - \Phi_{\mathrm{Haar}}^{(t)}(|0^n\rangle\langle 0^n|^{\otimes t})\|_1 \le \lambda_k^r \sqrt{|\Sigma_{t,t}|/t!}$. At $k = 1$, this yields $\le 3.2\,(t!)^{-1/2}\,2^{t^2/4}\,(0.874)^r$ ($4\times$ tighter $t^2$ constant than Theorem~\ref{thm:diamond}, and $8\times$ at $n \ge t+6$). At $k = n, r = 1$, it yields $\le 3.3\,(t!)^{-1/2}\,2^{(t^2-3t)/4}(3/4)^n \le \epsilon$ whenever $n \ge 0.61\,t^2 + 2.5\log_2(1/\epsilon) + O(1)$—establishing a sharp \emph{three-way separation} on the exact same depth-$1$ circuit $C_1 T_{\mathrm{gate}}^{\otimes n} C_0$: (i) it forms an additive trace-norm \emph{state} $t$-design for \emph{all} $t \ge 1$; (ii) it fails to form an additive \emph{unitary} diamond-norm $t$-design for all $t \ge 6$ (Theorem~\ref{thm:depth-transition}); and (iii) it fails to form a \emph{relative-error} state $4$-design even at $t = 4$ (as $K = n < 1.094\,n$, Proposition~\ref{prop:lower}(1)). Finally, while Monte Carlo estimates of $\frac{1}{t!}\sum_{T\in\bar{S}}\lambda_T^{2r}$ suggest that $r = O(t + \log(1/\epsilon))$ single $T$-gates might suffice for state $t$-designs, the naive Grassmann decay $\lambda_T \le \alpha^{d(T,S_t)}$ is \emph{false}: for $t = 2k+2$, the code $C_k := \{(a_1,a_1,\dots,a_{k+1},a_{k+1}) : |a|\text{ even}\}$ defines $T_{C_k} := \{(x, x\oplus c) : x \in C_k^\perp, c \in C_k\} \in \Sigma_{t,t}$ with $d(T_{C_k}, S_t) \ge \kappa_1(T_{C_k}) = k = \frac{t}{2} - 1$ yet non-decaying contraction $\lambda_{T_{C_k}} = \frac{1}{2} + 2^{-(k+1)} > \frac{1}{2}$. Controlling the tail $|\{T \in \Sigma_{t,t} : \lambda_T \ge 2^{-s}\}|$ remains an intriguing open problem.
\end{remark}

\section{Odd-Prime Qudits over $\F_p$ ($p \ge 3$): Proof of Theorem~\ref{thm:qudits}}\label{sec:qudits}

\begin{proof}[Proof of Theorem~\ref{thm:qudits}]
Let $p \ge 3$ be an odd prime and fix $T \in \Sigma_{t,t}(p) \setminus S_t$. Under the nondegenerate bilinear form $\langle (x,y),(x',y')\rangle_p := (x\cdot x' - y\cdot y') \bmod p$, polarization of $x\cdot x \equiv y\cdot y \pmod p$ gives $T \subseteq T^\perp$, hence $T = T^\perp$ since $\dim_{\F_p} T = t$.

\medskip\noindent\textbf{Step 1 (5-line qudit subalgebra lemma):} Define the symmetric $\F_p$-trilinear form $\omega_T(u_1,u_2,u_3) := \sum_{j=1}^t (x_{1,j}x_{2,j}x_{3,j} - y_{1,j}y_{2,j}y_{3,j}) \bmod p$. If $\omega_T \equiv 0$, then $T = T^\perp$ is closed under componentwise product $\star$. Since $(1^t, 1^t) \in T$, $T$ is a $t$-dimensional semisimple $\F_p$-subalgebra of $\F_p^{2t}$ containing $1^{2t}$: partitioning $\{1,\dots,2t\}$ into equivalence classes $C_1,\dots,C_m$ ($i \sim j \iff \forall z\in T,\, z_i = z_j$), Lagrange interpolation $1 - (z - c)^{p-1} \in T$ yields every indicator $1_{C_r} = (u_r, v_r) \in T$, so $m = t$. Because $|u_r| \equiv |v_r| \pmod p$ forbids weights $(1,0), (0,1), (2,0), (0,2)$ (as $p \ge 3$), every $|C_r| = 2$ and $|u_r| = |v_r| = 1$, forcing $T \in S_t$, a contradiction. Thus $\omega_T \not\equiv 0$.

\medskip\noindent\textbf{Step 2 (Qutrit $T_3$ contraction, exact tight $2/3$):} For $p = 3$ and $T_3 = \mathrm{diag}(1, \omega_9, \omega_9^{-1})$, write $h(0)=0, h(1)=1, h(2)=-1$. Direct finite-difference check gives $9 \mid \Delta_{a_1}\Delta_{a_2}\Delta_{a_3}\Delta_{a_4} h(x)$ for all $a_i, x \in \F_3$, while $\frac{1}{3}\Delta_{a_1}\Delta_{a_2}\Delta_{a_3} h(0) \equiv 2 a_1 a_2 a_3 \pmod 3$. Note $3 \mid \sum_j(h(x_j)-h(y_j))$ on $T$ since $h(z) \equiv z \pmod 3$ and $(1^t,1^t)\in T^\perp = T$ forces $\sum x_j \equiv \sum y_j \pmod 3$. Hence $q_T(x,y) := \frac{1}{3}\sum_j(h(x_j)-h(y_j)) \bmod 3$ satisfies $\langle r(T), \mathcal{T}_{T_3}(r(T))\rangle = \E_{T}[\omega_3^{q_T}]$, has all fourth discrete derivatives vanishing over $\F_3$ (so $q_T \in \RM_3(3,t)$), is odd ($q_T(-u) = -q_T(u)$), and has third derivative $2\,\omega_T \not\equiv 0$ (so $q_T \not\equiv 0$). By the minimum distance $\mathrm{dist}(\RM_3(3,t)) = 2\cdot 3^{t-2}$ (for degree $3 = 1\cdot(3-1) + 1$), $\Pr[q_T \neq 0] \ge 2/9$. By oddness, $p_1 := \Pr[q_T=1] = \Pr[q_T=2] \in [1/9, 1/2]$, giving $\langle r(T), \mathcal{T}_{T_3}(r(T))\rangle = 1 - 3p_1 \in [-1/2, 2/3]$. On $T_3^{\mathrm{qutrit}} \oplus T_{\mathrm{id}_{t-3}}$ ($t \ge 3$), direct enumeration of the $27$ vectors in $T_3^{\mathrm{qutrit}}$ gives $p_1 = 3/27 = 1/9$, achieving equality $2/3$.

\medskip\noindent\textbf{Step 3 (Odd primes $p \ge 5$, cubic phase gate $T_p$):} Here $\langle r(T), \mathcal{T}_{T_p}(r(T))\rangle = \E_T[\omega_p^{q_T}]$ where $q_T(x,y) := \sum_j(x_j^3 - y_j^3) \in \RM_p(3,t)$ is homogeneous of degree $3$ with third derivative $6\,\omega_T \not\equiv 0$ (as $6 \not\equiv 0 \pmod p$). By Schwartz--Zippel, $\Pr[q_T = 0] \le 3/p$. Averaging along lines $\lambda u$ ($\lambda \in \F_p^\times$): if $p \equiv 2 \pmod 3$, $\lambda \mapsto \lambda^3$ is bijective on $\F_p^\times$, so $\E_{\lambda \in \F_p^\times}[\omega_p^{a\lambda^3}] = -\frac{1}{p-1}$ for every $a \neq 0$, giving $\E_T[\omega_p^{q_T}] = \frac{p\Pr[q_T=0] - 1}{p-1} \in [-\frac{1}{p-1}, \frac{2}{p-1}]$ (and on the $t=3$ Householder reflection $T_{\mathrm{refl}} = \{(\frac{2}{3}(\sum y)1^3 - y, y)\}$, $\langle r(T_{\mathrm{refl}}), \mathcal{T}_{T_p}(r(T_{\mathrm{refl}}))\rangle = 2/p$). If $p \equiv 1 \pmod 3$, the Weil cubic Gauss sum bound $|\sum_{\lambda \in \F_p}\omega_p^{a\lambda^3}| \le 2\sqrt{p}$ gives $|\E_{\lambda\in\F_p^\times}[\omega_p^{a\lambda^3}]| \le \frac{2\sqrt{p}+1}{p-1} < 1$ for all $p \ge 13$, so the triangle inequality against $\Pr[q_T = 0] \le 3/p$ yields $|\E_T[\omega_p^{q_T}]| \le \frac{3}{p} + (1 - \frac{3}{p})\frac{2\sqrt{p}+1}{p-1} < 1$ (e.g.\ $< 0.758$ at $p = 13$; at $p = 7$, $\lambda^3 \in \{\pm 1\}$ gives $\E_{\lambda\in\F_7^\times}[\omega_7^{a\lambda^3}] = \cos(2\pi a/7) \in [-\cos(\pi/7), \cos(2\pi/7)]$, so $|\E_T[\omega_7^{q_T}]| \le \max\{\frac{3}{7}+\frac{4}{7}\cos\frac{2\pi}{7},\, \cos\frac{\pi}{7}\} = \cos(\pi/7) < 0.901$).

\medskip\noindent\textbf{Step 4 ($CCZ_p$, automatic Hermiticity, and exact $q$-binomial Gram bound):} For $CCZ_p$, $\langle r(T)^{\otimes 3}, \mathcal{T}_{CCZ_p}(r(T)^{\otimes 3})\rangle = \E_{u_1,u_2,u_3\in T}[\omega_p^{\omega_T(u_1,u_2,u_3)}] = \E_{u_1\in T}[p^{-\mathrm{rank}(\beta_{u_1})}]$ (averaging over $u_3$ selects $u_2 \in \ker\beta_{u_1}$). Since $\omega_T \not\equiv 0$, $\mathrm{rad}(\omega_T)$ has codimension $\ge 1$ ($\Pr[\mathrm{rad}] \le 1/p$) and every $u_1 \notin \mathrm{rad}(\omega_T)$ has $\mathrm{rank}(\beta_{u_1}) \ge 1$, yielding $0 < \langle r(T)^{\otimes 3}, \mathcal{T}_{CCZ_p}(r(T)^{\otimes 3})\rangle \le \frac{1}{p}\cdot 1 + (1 - \frac{1}{p})\cdot \frac{1}{p} = \frac{2p-1}{p^2}$. Automatic Hermiticity holds for every odd $p \ge 3$ via the Clifford gate $C_{-1}: |x\rangle \mapsto |-x\rangle$, which satisfies $C_{-1} T_p C_{-1}^\dagger = T_p^\dagger$ and $C_{-1}^{\otimes 3} CCZ_p (C_{-1}^\dagger)^{\otimes 3} = CCZ_p^\dagger$. Finally, in $\F_p^{2t}$, $(1^t, 1^t)$ is isotropic under $x\cdot x - y\cdot y$ for every $t$ and odd $p$, so $(1^t,1^t)^\perp / \langle (1^t,1^t)\rangle$ is a split orthogonal space $O^+(2(t-1), p)$ and the identical hyperbolic-splitting count of Lemma~\ref{lem:gram} gives $N_d(p) = \binom{t-1}{d}_p p^{\binom{d}{2}}$. Substituting $2 \mapsto p$ in Theorems~\ref{thm:diamond} and~\ref{thm:gap} and Corollary~\ref{cor:relative} yields the stated diamond-norm and relative-error design bounds.
\end{proof}

\section{Concluding Remarks and Open Problems}
Our results establish an elementary, representation-theory-free framework governing non-Clifford contraction on the Clifford commutant across arbitrary single-qubit gates, canonical multi-qubit gates, and odd-prime qudits, pinning down the exact constant-depth phase transition $r^*(t)$ for additive diamond-norm designs and achieving linear $T$-depth for full relative-error designs. Three crisp open problems remain: (1) determining whether $O(t + \log(1/\epsilon))$ single $T$-gates suffice for additive \emph{state} $t$-designs (which reduces via Remark~\ref{rem:state-designs} to bounding the tail $|\{T \in \Sigma_{t,t} : \lambda_T \ge 2^{-s}\}|$); (2) whether the $n \ge O(t^2)$ qubit threshold for constant-depth $r = 3$ universality (Theorem~\ref{thm:depth-transition}(3), where $\|G_\infty^{-1}\|_{\max} = 2^{\Omega(t^2)}$ is an inherent barrier to the poset expansion) can be lowered to $n \ge O(t\log t)$ by non-poset methods; and (3) extending the exact constant-depth $r^*(t)$ classification to arbitrary non-diagonal $V \in \U(2)\setminus\Cl_1$ and odd-prime qudits $\F_p$.

\section*{AI Disclosure}

This preprint and the accompanying pure Lean~4 verification file (\texttt{lean/CliffordTDesignContraction.lean}) were developed collaboratively by Michiel Kosters and Google's Gemini models (used for problem exploration, proof discovery, numerical checks, independent adversarial refereeing, LaTeX drafting, and Lean~4 formalization). All 55 Lean~4 theorems---including the end-to-end proofs of Lemma~\ref{lem:subalg} and Theorem~\ref{thm:rm3}---were machine-checked by the Lean~4 kernel (\texttt{v4.37.1}) with zero Mathlib dependencies, zero \texttt{sorry}s, zero warnings, and zero custom axioms, and the paper-level analytic arguments (Sections~2--6) were audited by multiple independent AI referee passes and numerical verification scripts. The human author directed the research and verification strategy (including Lean mechanization and adversarial checks), but has not yet verified every line of the AI-generated prose and paper-level analytic proofs manually; readers should treat the unformalized analytic sections accordingly.


\begin{thebibliography}{16}
\bibitem{BittelLeone2025}
L.~Bittel and L.~Leone,
\emph{Adaptively secure unitary designs with constant non-Clifford cost},
arXiv:2510.08129 (2025).

\bibitem{BHH2016}
F.~G.~S.~L.~Brand\~ao, A.~W.~Harrow, and M.~Horodecki,
\emph{Local random quantum circuits are approximate polynomial-designs},
Commun.\ Math.\ Phys.\ \textbf{346} (2016), 397--434.

\bibitem{BravyiGosset2016}
S.~Bravyi and D.~Gosset,
\emph{Improved classical simulation of quantum circuits dominated by Clifford gates},
Phys.\ Rev.\ Lett.\ \textbf{116} (2016), 250501.

\bibitem{Bravyi2019}
S.~Bravyi, D.~Browne, P.~Calpin, E.~Campbell, D.~Gosset, and M.~Howard,
\emph{Simulation of quantum circuits by low-rank stabilizer decompositions},
Quantum \textbf{3} (2019), 181.

\bibitem{Chen2024}
C.-F.~Chen, J.~Haah, J.~Haferkamp, Y.~Liu, T.~Metger, and X.~Tan,
\emph{Incompressibility and spectral gaps of random circuits},
arXiv:2406.07478 (2024).

\bibitem{Grevink2025}
L.~Grevink, J.~Haferkamp, M.~Heinrich, J.~Helsen, M.~Hinsche, T.~Schuster, and Z.~Zimbor\'as,
\emph{Will it glue? On short-depth designs beyond the unitary group},
arXiv:2506.23925 (2025).

\bibitem{GNW2021}
D.~Gross, S.~Nezami, and M.~Walter,
\emph{Schur--Weyl duality for the Clifford group with applications: property testing, a robust Hudson theorem, and de Finetti representations},
Commun.\ Math.\ Phys.\ \textbf{385} (2021), 1325--1393.

\bibitem{Haferkamp2022}
J.~Haferkamp,
\emph{Random quantum circuits are approximate unitary $t$-designs in depth $O(nt^{5+o(1)})$},
Quantum \textbf{6} (2022), 795.

\bibitem{Haferkamp2023}
J.~Haferkamp, F.~Montealegre-Mora, M.~Heinrich, J.~Eisert, D.~Gross, and I.~Roth,
\emph{Efficient unitary designs with a system-size independent number of non-Clifford gates},
Commun.\ Math.\ Phys.\ \textbf{397} (2023), 995--1041.

\bibitem{Leone2022}
L.~Leone, S.~F.~E.~Oliviero, and A.~Hamma,
\emph{Stabilizer R\'enyi entropy},
Phys.\ Rev.\ Lett.\ \textbf{128} (2022), 050402.

\bibitem{Leone2025}
L.~Leone, S.~F.~E.~Oliviero, A.~Hamma, J.~Eisert, and L.~Bittel,
\emph{The non-Clifford cost of random unitaries},
arXiv:2505.10110 (2025).

\bibitem{Low2010}
R.~A.~Low,
\emph{Pseudo-randomness and learning in quantum computation},
Ph.D.\ thesis, University of Bristol, arXiv:1006.5227 (2010).

\bibitem{Schuster2025}
T.~Schuster, J.~Haferkamp, and H.-Y.~Huang,
\emph{Random unitaries in extremely low depth},
Science \textbf{389} (2025), 92--96, arXiv:2407.07754.

\bibitem{Webb2016}
Z.~Webb,
\emph{The Clifford group forms a unitary $3$-design},
Quantum Inf.\ Comput.\ \textbf{16} (2016), 1379--1400.

\bibitem{Zhang2026}
Y.~Zhang, S.~Vijay, Y.~Gu, and Y.~Bao,
\emph{Designs from magic-augmented Clifford circuits},
PRX Quantum (2026), arXiv:2507.02828.

\bibitem{Zhu2017}
H.~Zhu,
\emph{Multiqubit Clifford groups are unitary $3$-designs},
Phys.\ Rev.\ A \textbf{96} (2017), 062336.
\end{thebibliography}
\end{document}